%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{mathrsfs}
\usepackage[margin=1.05in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\M}{\mathcal M}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Log}{\operatorname{Log}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\operatorname{id}}
\renewcommand{\Cap}{\operatorname{cap}}
\newcommand{\spec}{\operatorname{spec}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dd}{\,d}
\numberwithin{equation}{section}
\title[Affine semicircular determinants]{A variational formula for affine semicircular determinants}
\author{Sheng Yin}
\address{Institute for Advanced Study in Mathematics, Harbin Institute of Technology}
\email{sheng.yin@hit.edu.cn}
\date{\today}
\begin{document}
\begin{abstract}
We express the Fuglede--Kadison determinant of an affine pencil in free semicircular operators as an infimum over positive definite matrices.
The infimum is attained if and only if the pencil is invertible as a bounded operator, in which case its minimizer is unique.
At zero constant term, a scalar rescaling recovers the determinant-capacity identity of Mai and Speicher.
For selfadjoint coefficients we compare the formula with a strictly constrained Hilbert--Schmidt variational principle and establish ordered min--max formulas under their respective positivity hypotheses.
For strictly positive pencils, the determinant is given by a constrained minimum whose feasible set is defined by a linear matrix inequality.
Applications to Brown measure include a uniform determinant lower bound, restrictions on atoms, radial distribution formulas, and a Hessian formula for the regularized density.
\end{abstract}
\maketitle
\tableofcontents
\input{sections/introduction}
\input{sections/dyson}
\input{sections/main-proof}
\input{sections/imaginary-hs}
\input{sections/positive-pencils}
\input{sections/ordered-minmax}
\input{sections/spectral}
\appendix
\input{sections/comparison-appendix}
\bibliographystyle{yin-amsalpha}
\bibliography{references}
\end{document}

%% file: sections/introduction.tex
\section{Introduction}\label{sec:introduction}

This exploration was motivated by a question posed by Roland Speicher in his blog \cite{Spe26}: whether the Fuglede--Kadison determinant formula for centered operator-valued semicircular elements extends to arbitrary mean.
It also serves as an experiment in working with LLMs to investigate open-ended mathematical problems.
The main merit of this work is to provide a concrete expression for the Fuglede--Kadison determinant of an affine semicircular pencil with arbitrary mean, extending the known results for centered cases.
\medskip

The Fuglede--Kadison determinant extends the normalized absolute determinant of a matrix to operators in a finite tracial von Neumann algebra.
For a matrix-valued semicircular element with zero mean, Mai and Speicher \cite[Theorem 1.2]{MS24} express this determinant through the capacity of a completely positive map determined by the coefficients.
A deterministic term changes the question substantially.
Such terms arise in particular when one studies the determinant of $T-z$ as a function of the parameter $z$.

In this paper we express the Fuglede--Kadison determinant of an affine semicircular pencil with complex matrix coefficients as an infimum over positive definite matrices.
We prove that the infimum is attained exactly when the pencil is invertible, and determine the unique minimizer in that case.

\subsection{Setting and the coefficient maps}
Let $(\M,\tau)$ be a finite von Neumann algebra with faithful normal tracial state.
Throughout, $n\ge1$ and $s_1,\ldots,s_n\in\M$ are freely independent standard semicircular elements.
Each has spectral density $(2\pi)^{-1}\sqrt{4-t^2}$ on $[-2,2]$.

For $m\ge1$, write $\Tr_m$ for the unnormalized trace, $\tr_m:=\Tr_m/m$, $\varphi_m:=\tr_m\otimes\tau$, and $E_m:=\id_{M_m(\C)}\otimes\tau$.
On $M_m(\C)$ we use the Hilbert--Schmidt inner product $\langle x,y\rangle:=\Tr_m(x^*y)$ and norm $\|x\|_{\rm HS}:=\Tr_m(x^*x)^{1/2}$.
The notation $b>0$ means that the matrix $b$ is positive definite, while $b\ge0$ means positive semidefinite.
The identity matrix of size $m$ is written $1_m$, following \cite[Section 2.2]{MS24}.

\begin{definition}\label{def:determinant-capacity}
For $Y\in M_m(\M)$, let $\mu_{|Y|}$ be the spectral probability measure of $|Y|:=(Y^*Y)^{1/2}$ under $\varphi_m$.
We use the Fuglede--Kadison determinant
\begin{equation}\label{eq:fk-definition}
 \Delta(Y):=\exp\left(\int_{[0,\infty)}\log t\dd\mu_{|Y|}(t)\right),
 \qquad \log0=-\infty,\quad \exp(-\infty)=0.
\end{equation}
For $b\in M_m(\C)$, put $\Delta_m(b):=|\det b|^{1/m}$.
For a completely positive map $\eta:M_m(\C)\to M_m(\C)$, its capacity is
\begin{equation}\label{eq:capacity-definition}
 \Cap(\eta):=\inf_{b>0}\frac{\det\eta(b)}{\det b}.
\end{equation}
\end{definition}
These are the conventions of \cite[Definitions 1.1 and 2.1]{MS24}; see also \cite{FK52,Gur04}.
Complete positivity means that every matrix amplification of the map preserves positivity.
In particular, maps of the form $b\mapsto\sum_j a_jba_j^*$ have this property \cite[Section 2.2]{MS24}.
The quotient in \eqref{eq:capacity-definition} is the homogeneous form of the definition with $\det b=1$.
Capacity also connects this determinant problem with operator scaling and noncommutative rank; see \cite[Sections 1.1--1.3]{GGOW20}.
The homogeneous function $\log\det\eta(b)-\log\det b$ is studied by geodesically convex optimization in \cite[Section 1.1]{AZGL+18}.

\begin{definition}\label{def:affine-pencil}
For $n\ge1$ and $a_0,a_1,\ldots,a_n\in M_m(\C)$, an affine semicircular pencil is the operator
\begin{equation}\label{eq:affine-pencil}
 S:=a_0+\sum_{j=1}^n a_j\otimes s_j\in M_m(\M).
\end{equation}
Here $a_0$ denotes $a_0\otimes1_{\M}$.
We use the same convention for other matrices in $M_m(\C)$.
We associate to the coefficients $a_1,\ldots,a_n$ the complex-linear maps
\begin{equation}\label{eq:coefficient-maps}
 \eta(b):=\sum_{j=1}^n a_jba_j^*,\qquad
 \rho(b):=\sum_{j=1}^n a_jba_j,
 \qquad b\in M_m(\C).
\end{equation}
\end{definition}
This terminology includes nonselfadjoint coefficients, as does the semicircular matrix convention in \cite[p.~3]{MS24}.
When we require selfadjoint coefficients, we state that assumption separately.
The maps $\eta$ and $\rho$ follow the notation of \cite[Theorem 1.2 and Lemma 3.5(ii)]{MS24}.

At $a_0=0$, the identity of Mai and Speicher is
\begin{equation}\label{eq:centered-capacity}
 \Delta\left(\sum_j a_j\otimes s_j\right)
       =e^{-1/2}\Cap(\eta)^{1/(2m)}.
\end{equation}
For a nonzero constant term, $a_0$ and $\eta$ alone do not determine the determinant.
Indeed, let $s$ be standard semicircular and $t>2$.
The scalar pencils $t+s$ and $t+is$ have the same constant term and the same map $\eta(b)=b$, but
\begin{equation}\label{eq:phase-obstruction}
 \Delta(t+s)<t<\Delta(t+is).
\end{equation}
Strict concavity of the logarithm gives $\tau\log(t+s)<\log t$, whereas $\tfrac12\tau\log(t^2+s^2)>\log t$.
Their maps $\rho$ are respectively $b\mapsto b$ and $b\mapsto-b$.
The general formula below retains this additional information.
Its appearance can also be seen directly in the covariance of the selfadjoint block operator associated with $S$.

\subsection{The general formula and attainment}
For each $b>0$, define
\begin{equation}\label{eq:inner-map}
 H_b:=1_m+\eta(b),\qquad
 \mathcal T_b(Y):=H_bYb^{-1}+\rho(Y^*),\quad Y\in M_m(\C).
\end{equation}
This is a real-linear map on the real vector space of complex matrices.
Its invertibility for every $b>0$ is part of the next theorem.

\begin{theorem}\label{thm:main}
Let $S$ be the pencil in Definition~\ref{def:affine-pencil}, with arbitrary complex coefficient matrices.
For every $b>0$, the map $\mathcal T_b$ in \eqref{eq:inner-map} is invertible as a real-linear map on $M_m(\C)$.
Write $Z_b:=\mathcal T_b^{-1}(a_0)$.
Then
\begin{equation}\label{eq:main-determinant}
 \Delta(S)=e^{-1/2}\inf_{b>0}
 \left[\frac{\det(1_m+\eta(b))}{\det b}\right]^{1/(2m)}
 \exp\left[\frac1{2m}\operatorname{Re}\Tr_m(a_0^*Z_b)\right].
\end{equation}
Define
\begin{equation}\label{eq:main-action}
 \mathcal V(b):=\log\det H_b-\log\det b-m
                 +\operatorname{Re}\Tr_m(a_0^*Z_b).
\end{equation}
The following conditions are equivalent:
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item the infimum in \eqref{eq:main-determinant} is attained;
\item $\mathcal V$ has a critical point on the positive definite cone;
\item $S$ is invertible in the bounded operator algebra $M_m(\M)$.
\end{enumerate}
When these conditions hold, let $b_*$ denote the unique minimizer, which is also the unique critical point of $\mathcal V$, and put $Z_{b_*}:=\mathcal T_{b_*}^{-1}(a_0)$.
Then
\begin{equation}\label{eq:main-optimizer}
 b_*=E_m((S^*S)^{-1}),\qquad Z_{b_*}=E_m((S^*)^{-1}).
\end{equation}
\end{theorem}

Equivalently,
\[
 \log\Delta(S)=\frac1{2m}\inf_{b>0}\mathcal V(b).
\]
The minimizers are the same as in \eqref{eq:main-determinant}.
Here a critical point means that the first variation of $\mathcal V$ vanishes in every selfadjoint matrix direction.

The real-linear equation for $Z_b$ eliminates an auxiliary matrix from a strictly concave real quadratic maximization, whose value is the nonnegative correction $\operatorname{Re}\Tr_m(a_0^*Z_b)$; see \eqref{eq:inner-maximum}.
For each $\varepsilon>0$, adding $\varepsilon^2\Tr_m b$ to $\mathcal V(b)$ gives a coercive problem with unique minimizer $E_m((S^*S+\varepsilon^21_m)^{-1})$; see \eqref{eq:regularized-optimizer} and \eqref{eq:scaled-minimum}.

At zero constant term, $Z_b=0$ for every trial, and
\begin{equation}\label{eq:capacity-reduction}
 \inf_{b>0}\frac{\det(1_m+\eta(b))}{\det b}=\Cap(\eta).
\end{equation}
For the lower bound, use $1_m+\eta(b)\ge\eta(b)$ and determinant monotonicity.
Conversely, for every fixed $c>0$, substituting $b=tc$ and letting $t\rightarrow\infty$ gives
\[
 \frac{\det(1_m+\eta(tc))}{\det(tc)}
   =\frac{\det(t^{-1}1_m+\eta(c))}{\det c}
   \rightarrow\frac{\det\eta(c)}{\det c}.
\]
Taking the infimum over $c$ proves \eqref{eq:capacity-reduction}.
Hence our formula recovers \eqref{eq:centered-capacity} directly.
The proof of Theorem~\ref{thm:main} uses the semicircular Dyson equation, rather than the centered determinant identity, to establish the general formula.

\subsection{Other variational descriptions}
For selfadjoint coefficients, two further descriptions of $\Delta(S)$ use different trial domains.
The first is a strict-domain version of the formula displayed in Speicher's public discussion~\cite{Spe26}.
For $c>0$, put $\mathcal C_c(x):=cxc$ and
\begin{equation}\label{eq:hs-domain}
 \mathcal B_\eta:=
 \{c>0:\mathcal C_c-\eta>0\text{ on }M_m(\C)\}.
\end{equation}
Here strict positivity is with respect to the Hilbert--Schmidt inner product $\langle\cdot,\cdot\rangle$.

\begin{proposition}[Strict Hilbert--Schmidt formula]\label{prop:hs-formula}
Assume $a_j=a_j^*$ for $0\le j\le n$.
For every $c\in\mathcal B_\eta$, the map $\mathcal C_c+\eta$ is invertible.
Put $h_c:=(\mathcal C_c+\eta)^{-1}(a_0)$.
Then
\begin{equation}\label{eq:hs-determinant}
 \Delta(S)=e^{-1/2}\inf_{c\in\mathcal B_\eta}
       \Delta_m(c)\exp\left(\frac1{2m}\Tr_m(a_0h_c)\right).
\end{equation}
\end{proposition}
Section~\ref{sec:imaginary-hs} proves this formula and compares its trial domain and quadratic correction with those of Theorem~\ref{thm:main}.
Independently, Kargin \cite[Theorems 1.1 and 1.4 and Corollary 1.5]{Kar26} proved a geodesically convex variational formula of this type for selfadjoint coefficients on the closed feasible set $\{c>0:\mathcal C_c-\eta\ge0\}$, with the quadratic correction written as a supremum over selfadjoint matrices.
That work also gives a direct proof of the centered Mai--Speicher identity, treats the Brown measure by hermitization, and in its Section~8.2 derives the selfadjoint case of Theorem~\ref{thm:main} from the closed-domain formula.

The second description applies to strictly positive pencils, meaning $S\ge\gamma1_m$ for some $\gamma>0$.
Here the determinant is given by a minimum over matrices $b>0$ satisfying $b^{-1}\le a_0-\eta(b)$, that is, over supersolutions of the selfadjoint Dyson equation $q^{-1}=a_0-\eta(q)$.
By a Schur complement, this nonlinear condition is equivalent to positivity of a block matrix depending affinely on $b$.
\begin{definition}\label{def:positive-feasibility}
For $b>0$, put
\begin{equation}\label{eq:positive-lmi}
 L(b):=\begin{pmatrix}a_0-\eta(b)&1_m\\1_m&b\end{pmatrix}.
\end{equation}
The feasible and strictly feasible sets are respectively
\begin{equation}\label{eq:feasible-set}
 \mathcal B:=\{b>0:L(b)\ge0\},\qquad
 \mathcal B_{\rm str}:=\{b>0:L(b)>0\}.
\end{equation}
\end{definition}
Thus $b\in\mathcal B$ exactly when $b^{-1}\le a_0-\eta(b)$, and $b\in\mathcal B_{\rm str}$ exactly when this inequality is strict.
On these sets we minimize
\begin{equation}\label{eq:positive-objective}
 J(b):=-\log\det b+\Tr_m(a_0b)-\tfrac12\Tr_m(b\eta(b))-m.
\end{equation}

\begin{theorem}[Strictly positive pencils]\label{thm:positive}
Assume $a_j=a_j^*$ for $0\le j\le n$.
The pencil $S$ is strictly positive if and only if $\mathcal B_{\rm str}$ is nonempty.
Under this hypothesis,
\begin{equation}\label{eq:positive-minimum}
 \Delta(S)=\exp\left(\frac1m\min_{b\in\mathcal B}J(b)\right)
          =\exp\left(\frac1m\inf_{b\in\mathcal B_{\rm str}}J(b)\right).
\end{equation}
The minimum is attained uniquely at $q:=E_m(S^{-1})$, which satisfies
\[
 q^{-1}=a_0-\eta(q),\qquad q\le b\quad(b\in\mathcal B).
\]
The infimum on $\mathcal B_{\rm str}$ is not attained.
\end{theorem}
Section~\ref{sec:positive} proves the theorem and relates $q$ to the minimizer $b_*=E_m(S^{-2})$ in Theorem~\ref{thm:main}.

Section~\ref{sec:ordered-minmax} gives ordered min--max formulas for scalar pencils, commuting coefficients and isotropic covariance, and a separate matrix formula when $\eta$ is strictly positive as a Hilbert--Schmidt operator.

\subsection{Consequences for Brown measure}
For arbitrary complex coefficient matrices, let $T:=a_0+\sum_j a_j\otimes s_j$.
The Brown measure $\mu_T$ is the probability measure whose logarithmic potential is $u(z):=\log\Delta(T-z1_m)$; the precise convention is recalled in Section~\ref{sec:spectral}, following \cite[Chapter 11, Section 9]{MS17}.
Spectral shifts in Theorem~\ref{thm:main} therefore give $u$ and the spectral criterion
\[
 z\notin\spec(T)
 \quad\Longleftrightarrow\quad
 \text{the infimum for $T-z1_m$ is attained}.
\]
Theorem~\ref{thm:main} and the nonnegative quadratic correction in \eqref{eq:main-action} give the following consequence.

\begin{corollary}[Capacity bound and absence of atoms]\label{cor:brown-capacity}
For every $z\in\C$,
\begin{equation}\label{eq:intro-uniform-bound}
 \Delta(T-z1_m)\ge e^{-1/2}\Cap(\eta)^{1/(2m)}.
\end{equation}
If $\Cap(\eta)>0$, then $\mu_T$ has no atoms.
\end{corollary}
The proof is given in Section~\ref{subsec:brown-atoms}, where Proposition~\ref{prop:brown-atoms} also shows that every atom of $\mu_T$ lies in $\spec(a_0)$ without a capacity assumption.

When both $a_0$ and $\rho$ vanish, Theorem~\ref{thm:main} determines the radial distribution and the operator spectrum.
This includes linear combinations of free circular elements with matrix coefficients; see Example~\ref{ex:brown-circular-coefficients}.
Write $r(\eta)$ for the spectral radius of $\eta$, the maximum modulus of its eigenvalues.

\begin{proposition}[Radial Brown measure]\label{prop:brown-radial}
Assume $a_0=0$ and $\rho=0$.
The logarithmic potential has the form $u(z)=f(|z|^2)$, where $f$ is finite, continuously differentiable, nondecreasing and concave on $(0,\infty)$.
Its radial distribution is
\begin{equation}\label{eq:brown-radial-cdf}
 F(s):=\mu_T(\{|z|^2\le s\})=2sf'(s),\qquad s>0.
\end{equation}
The measure $\mu_T$ is absolutely continuous with respect to planar area on $\C\setminus\{0\}$.
If $\Cap(\eta)>0$, it is absolutely continuous on all of $\C$.
Moreover,
\begin{equation}\label{eq:brown-spectral-disk}
 \spec(T)=\{z\in\C:|z|^2\le r(\eta)\}.
\end{equation}
\end{proposition}
Section~\ref{subsec:brown-radial} proves this proposition and gives the distribution in terms of regularized minimizers, together with bounds for the density.
For general coefficients, Section~\ref{subsec:brown-density} computes the Laplacian of the regularized logarithmic potential through the Hessian at the minimizer.

\subsection{Proof mechanism and organization}
Mai and Speicher obtain the centered identity \eqref{eq:centered-capacity} through operator scaling of the covariance map \cite[Sections 3.2--3.4]{MS24}.
Our proof of Theorem~\ref{thm:main} works instead with the Dyson equation of the selfadjoint hermitization $\mathscr H=\left(\begin{smallmatrix}0&S\\S^*&0\end{smallmatrix}\right)$ and recovers the centered case through \eqref{eq:capacity-reduction}.

Adding $\varepsilon^2\Tr_m b$ to $\mathcal V$ and substituting $c=\varepsilon^2b$ gives a regularized objective with compact sublevel sets in the positive definite cone, so it has a global minimizer.
This objective is obtained from a real-valued Dyson action on $2m\times2m$ block matrices by minimizing and maximizing over two of its matrix variables, so every critical point of the objective yields a solution of the Dyson equation of $\mathscr H$ at $i\varepsilon$.
A trace inequality shows that this block solution has the sign of imaginary part that selects the resolvent solution, and uniqueness of that solution identifies it with the matrix-valued resolvent of $\mathscr H$.
Hence the regularized objective has a unique critical point, and the trace of the Dyson equation turns its minimum into $2m\log\Delta_\varepsilon(S)$.
The regularizer is then removed: $\varepsilon^2\Tr_m b\ge0$ gives the lower bound $\inf_{b>0}\mathcal V(b)$, testing a fixed $b>0$ gives the matching upper bound as $\varepsilon\downarrow0$, and $\log\Delta_\varepsilon(S)$ decreases to $\log\Delta(S)$.

For attainment, a trace inequality at a critical point $b$ of $\mathcal V$ shows that $Z_b$ is invertible and yields two matrix identities relating $b$, $Z_b$ and the coefficients.
On the full Fock space, these identities factor $S$, up to an invertible matrix factor, into two operators of the form identity plus a creation or annihilation part.
Geometric decay of the powers of an associated positive map inverts both factors by norm-convergent series.
The resulting bounded inverse of $S$ identifies $b$ and $Z_b$ with $E_m((S^*S)^{-1})$ and $E_m((S^*)^{-1})$ through its vacuum coefficients.
Conversely, if $S$ is boundedly invertible, the regularized minimizers converge to $E_m((S^*S)^{-1})$, which therefore attains the infimum.
This proof is independent of the later Hilbert--Schmidt comparison and of the applications to Brown measure.

Proposition~\ref{prop:hs-formula} compares the two trial domains through the bijection of Lemma~\ref{lem:hs-coordinates}, which matches the determinant factors.
A pointwise comparison of the quadratic corrections gives one inequality between the infima, and the global estimate of Lemma~\ref{lem:hs-global} gives the other.
Theorem~\ref{thm:positive} rests on a square completion of $b^{1/2}Sb^{1/2}$ on the full Fock space.
A Cauchy--Schwarz estimate at the vacuum vector shows that $E_m(S^{-1})$ is the least feasible matrix, and strict concavity of the derivative of $J$ along segments starting there proves its unique minimality.

Section~\ref{sec:dyson} establishes the common Dyson and spectral tools.
Section~\ref{sec:main-proof} proves Theorem~\ref{thm:main}.
Section~\ref{sec:imaginary-hs} treats imaginary constant terms and proves Proposition~\ref{prop:hs-formula}.
Section~\ref{sec:positive} proves Theorem~\ref{thm:positive}, and Section~\ref{sec:ordered-minmax} establishes the ordered min--max principles.
Section~\ref{sec:spectral} proves Corollary~\ref{cor:brown-capacity} and Proposition~\ref{prop:brown-radial} and develops further applications to spectra and Brown measure.
Appendix~\ref{app:comparison} proves Lemma~\ref{lem:hs-global}, the global comparison used in Section~\ref{sec:imaginary-hs}.

\subsection*{Disclosure of AI Assistance}
The author used \href{https://github.com/vtejdn/acme}{ACME}, a framework for autonomous and collaborative mathematical exploration, in this research.
The author set the research objectives and guided key decisions.
Within this framework, AI agents autonomously explored possible solutions and proof strategies.

The research materials and exploration records are publicly available in the author's \href{https://github.com/vtejdn/yin-math-research}{GitHub repository} under Task F0008.
The manuscript records the exploration and its findings, which are shared openly for interested readers.

%% file: sections/dyson.tex
\section{Preliminaries and the Dyson equation}\label{sec:dyson}

We use the determinant and trace conventions introduced in Section~\ref{sec:introduction}.
In particular, all operator determinants use the normalized trace of the relevant matrix size.
We use multiplicativity and the block-diagonal determinant rule as in \cite[Proposition 2.3]{MS24}.

\subsection{The matrix Cauchy transform}
Consider first any selfadjoint pencil
\[
 K=A\otimes1+\sum_j B_j\otimes s_j\in M_d(\M),
 \qquad A=A^*,\quad B_j=B_j^*\in M_d(\C).
\]
Put $\Theta(b):=\sum_jB_jbB_j$ for $b\in M_d(\C)$.

\begin{definition}\label{def:cauchy-transform}
The matrix-valued Cauchy transform of $K$ is
\[
 G(w):=E_d((w1_d-K)^{-1}),\quad \operatorname{Im}w>0.
\]
\end{definition}
We use the resolvent convention of \cite[Chapter 9, (9.5)]{MS17}.
The operator-valued semicircular moment rule gives the \emph{Dyson equation}
\begin{equation}\label{eq:dyson-general}
 G(w)^{-1}=w1_d-A-\Theta(G(w)),\qquad \operatorname{Im}G(w)<0.
\end{equation}
Here $\operatorname{Im}G:=(G-G^*)/(2i)$, and the inequality is negative definiteness.
The source input is \cite[Chapter 9, Definition 10, Theorem 11 and Proposition 13]{MS17}.
Writing $Q_k:=E_d(K^k)$ ($k\ge0$), the moment recursion is
\[
 Q_0=1_d,\qquad Q_k=AQ_{k-1}
       +\sum_{\substack{r+s=k-2\\r,s\ge0}}\Theta(Q_r)Q_s.
\]
The empty sum is zero.
Inserting this recursion into the convergent large-$|w|$ resolvent series proves \eqref{eq:dyson-general} there; analytic continuation proves it throughout the upper half-plane.

The imaginary-part condition selects exactly one solution at each $w$.
With $\widetilde W:=iG$ and $\widetilde V:=-i(w1_d-A)$, the equation takes the positive-real-part form $\widetilde V\widetilde W+\Theta(\widetilde W)\widetilde W=1_d$ studied in \cite[Theorem 2.1 and Section 3]{HRFS07} by holomorphic contraction.
We include a direct proof because its estimate also gives the invertibility needed when differentiating the Dyson equation.
Suppose $G_1,G_2$ are solutions and put $V_j:=-\operatorname{Im}G_j>0$, $v:=\operatorname{Im}w$.
Taking imaginary parts of the inverse equation gives
\begin{equation}\label{eq:imaginary-balance}
 V_j=G_j(v1_d+\Theta(V_j))G_j^*
     =G_j^*(v1_d+\Theta(V_j))G_j.
\end{equation}
For $D:=G_1-G_2$ we have $D=G_1\Theta(D)G_2$.
After setting
\[
 W:=V_1^{-1/2}DV_2^{-1/2},\quad
 L_i:=V_1^{-1/2}G_1B_iV_1^{1/2},\quad
 R_i:=V_2^{1/2}B_iG_2V_2^{-1/2},
\]
this becomes $W=\sum_iL_iWR_i$.
Equation~\eqref{eq:imaginary-balance} implies $\sum_iL_iL_i^*<1_d$ and $\sum_iR_i^*R_i<1_d$.
The row and column operator norm estimate therefore gives
\[
 \|W\|\leq
 \left\|\sum_iL_iL_i^*\right\|^{1/2}
 \left\|\sum_iR_i^*R_i\right\|^{1/2}\|W\|<\|W\|
\]
unless $W=0$.
This proves uniqueness.
We call this selected solution the \emph{resolvent solution}; no choice among real algebraic roots is implicit in the notation.
Taking $G_1=G_2=G$ in the same estimate shows that $X\mapsto G\Theta(X)G$ is a strict contraction in the norm $\|V^{-1/2}XV^{-1/2}\|$, where $V:=-\operatorname{Im}G$.
Consequently $X\mapsto X-G\Theta(X)G$ is invertible.
We use uniqueness to identify the variational critical points in Sections~\ref{sec:main-proof} and~\ref{sec:ordered-minmax}, and this invertibility for the derivatives in Section~\ref{subsec:brown-density}.

\subsection{Integrating the Cauchy transform}
The covariance is symmetric for the bilinear trace pairing: $\Tr_d(\Theta(X)Y)=\Tr_d(X\Theta(Y))$.
Choose the analytic logarithm of $\det G(w)$ compatible with $G(w)\sim w^{-1}1_d$ at infinity.
Then
\begin{equation}\label{eq:primitive}
 F(w):=-\frac1d\log\det G(w)
        +\frac1{2d}\Tr_d(\Theta(G(w))G(w))
      =\varphi_d(\Log(w1_d-K)).
\end{equation}
To prove this identity, differentiate \eqref{eq:dyson-general} and take the trace to obtain
\[
 \Tr_d G=-\Tr_d(G^{-1}G')+\Tr_d(\Theta(G)G').
\]
Thus both sides of \eqref{eq:primitive} have derivative $\tr_dG$.
Both are $\log w+o(1)$ as $w=it$ tends to infinity, which fixes the additive constant.
Taking real parts gives
\begin{equation}\label{eq:selfadjoint-potential}
 \log\Delta(K-w1_d)
 =-\frac1d\log|\det G(w)|
       +\frac1{2d}\operatorname{Re}\Tr_d(\Theta(G(w))G(w)).
\end{equation}

The identity extends to a real spectral gap by continuity.
It fixes the value at a resolvent solution; an extremum over free trial matrices requires a separate argument.
Related finite log-determinant expressions, evaluated at solutions of deterministic resolvent equations, occur in the random-matrix deterministic equivalents of \cite[Theorem 4.1]{HLN07}.
The shared method is integration of the resolvent; the minimization over arbitrary positive matrix trials is established in Section~\ref{sec:main-proof}.

\subsection{Selfadjoint blocks and regularization}\label{subsec:hermitization}
For the general pencil $S$ define its hermitization by
\begin{equation}\label{eq:hermitization}
 \mathscr H:=\begin{pmatrix}0&S\\S^*&0\end{pmatrix},\qquad
 A:=\begin{pmatrix}0&a_0\\a_0^*&0\end{pmatrix},\qquad
 B_j:=\begin{pmatrix}0&a_j\\a_j^*&0\end{pmatrix}.
\end{equation}
This is a selfadjoint pencil of size $2m$; see \cite[Section 3]{MS24} and \cite[Chapter 11, Section 9]{MS17} for this block construction.
Put $\Theta(b):=\sum_jB_jbB_j$ and
\[
 \eta^*(b):=\sum_j a_j^*ba_j,\qquad
 \rho^*(b):=\sum_j a_j^*ba_j^*.
\]
These are the Hilbert--Schmidt adjoints of $\eta$ and $\rho$.
We follow the notation of \cite[Lemma 3.5(ii)]{MS24}.
Direct multiplication gives
\begin{equation}\label{eq:full-covariance}
 \Theta\begin{pmatrix}b_{11}&b_{12}\\b_{21}&b_{22}\end{pmatrix}
 =\begin{pmatrix}\eta(b_{22})&\rho(b_{21})\\
                  \rho^*(b_{12})&\eta^*(b_{11})\end{pmatrix}.
\end{equation}
This displays the role of $\rho$ anticipated in the introduction.

For $\varepsilon>0$, set
\begin{equation}\label{eq:regularized-determinant}
 \log\Delta_\varepsilon(S)
       :=\tfrac12\varphi_m\log(S^*S+\varepsilon^21_m).
\end{equation}
The operators $S^*S$ and $SS^*$ have the same tracial spectral distribution, including at zero, by polar decomposition and traciality.
Since $\mathscr H^2=\operatorname{diag}(SS^*,S^*S)$, the resolvent $G_\varepsilon:=E_{2m}((i\varepsilon 1_{2m}-\mathscr H)^{-1})$ satisfies
\begin{equation}\label{eq:regularized-primitive}
 \log\Delta_\varepsilon(S)
 =-\frac1{2m}\log|\det G_\varepsilon|
  +\frac1{4m}\operatorname{Re}\Tr_{2m}(\Theta(G_\varepsilon)G_\varepsilon).
\end{equation}
This follows from \eqref{eq:selfadjoint-potential}.
Monotone spectral integration gives $\log\Delta_\varepsilon(S)\downarrow\log\Delta(S)$, also when the limit is $-\infty$.

\subsection{Positive maps and spectral gaps}\label{subsec:gap-tools}
We record a positive-map spectral-radius criterion used throughout the paper together with Stieltjes inversion for identifying spectral gaps from the matrix Cauchy transform.
For a linear map on a finite-dimensional space, write $r(\Psi)$ for its spectral radius, the largest modulus of its eigenvalues.
Suppose $\Psi:M_m(\C)\to M_m(\C)$ is a positive linear map and $W>0$ satisfies $W-\Psi(W)>0$.
Put $\theta:=\|W^{-1/2}\Psi(W)W^{-1/2}\|\in[0,1)$, so that $\Psi(W)\le\theta W$.
Positivity of $\Psi$ gives $0\le\Psi^k(W)\le\theta^k W$ by induction for every $k\ge0$.
Every selfadjoint $x\in M_m(\C)$ satisfies $-\alpha W\le x\le\alpha W$ with $\alpha:=\|W^{-1/2}xW^{-1/2}\|$, hence $-\alpha\theta^k W\le\Psi^k(x)\le\alpha\theta^k W$; splitting an arbitrary $x\in M_m(\C)$ into selfadjoint parts yields $\|\Psi^k\|=O(\theta^k)$.
Consequently $r(\Psi)\le\theta<1$, and in finite dimension $(\id-\Psi)^{-1}=\sum_{k\ge0}\Psi^k$ converges in norm and preserves positivity.
This is the finite-dimensional positive-map form of the strict Stein criterion; see \cite[Lemma 5.5 and Theorem 5.9]{Pop03} for its relation to similarity to a strict contraction.

Next let $K=K^*\in M_d(\M)$, with scalar spectral measure $\nu_K$, and let $g(w):=E_d((w1_d-K)^{-1})$.
For real $a<b$,
\begin{align}
 -\lim_{v\downarrow0}\frac1\pi
     \int_a^b\operatorname{Im}\tr_d g(x+iv)\dd x
   &=\nu_K((a,b))+\tfrac12\nu_K(\{a,b\}),
       \label{eq:stieltjes-interval}\\
 -\lim_{v\downarrow0}v\operatorname{Im}\tr_d g(x+iv)
   &=\nu_K(\{x\}).\label{eq:stieltjes-atom}
\end{align}
To verify the first formula, integrate the kernel $v/((x-t)^2+v^2)$ over $x\in(a,b)$ and then over $\nu_K$.
The normalized inner integral is bounded by one and tends to the indicator of $(a,b)$ with half weights at its endpoints.
The second formula follows in the same way from $v^2/((x-t)^2+v^2)$.
Dominated convergence proves both assertions.

Faithfulness implies $\supp\nu_K=\spec(K)$: every nonzero spectral projection has positive trace.
Consequently, if the matrix Cauchy transform $g$ continues analytically across a real interval and has selfadjoint values there, that interval is a spectral gap.
On its compact subintervals the imaginary part tends uniformly to zero, so \eqref{eq:stieltjes-interval} gives zero mass.
The converse follows from the operator resolvent.
This criterion concerns continuation of the matrix Cauchy transform, not an arbitrary solution of the matrix equation at a real parameter.

%% file: sections/main-proof.tex
\section{Proof of the general formula and attainment}\label{sec:main-proof}

We retain the notation of Theorem~\ref{thm:main} and the block covariance in \eqref{eq:full-covariance}.
All traces in this section are unnormalized.
Adjoints of maps are taken for the Hilbert--Schmidt inner product unless stated otherwise.

\subsection{A coercive regularization}
Fix $\varepsilon>0$; our goal is the identity $\min_{c>0}\mathcal F_\varepsilon(c)=2m\log\Delta_\varepsilon(S)$, with $\mathcal F_\varepsilon$ defined below.
We use the scaled trial $c=\varepsilon^2b$, so the added term $\varepsilon^2\Tr_m b$ becomes $\Tr_m c$ and controls escape to infinity.
For $c>0$, put
\[
 C:=\varepsilon^21_m+\eta(c),\qquad
 \mathcal L_{\varepsilon,c}(Y):=CYc^{-1}+\rho(Y^*).
\]
On the real vector space $M_m(\C)$ use the inner product $\langle X,Y\rangle_{\R}:=\operatorname{Re}\Tr_m(X^*Y)$.
The map $\mathcal L_{\varepsilon,c}$ is selfadjoint for this inner product, and its quadratic form is
\begin{equation}\label{eq:quadratic-form}
 B_{\varepsilon,c}(Y):=\Tr_m(Y^*CYc^{-1})
             +\operatorname{Re}\Tr_m(Y^*\rho(Y^*)).
\end{equation}
For the second summand, symmetry follows from cyclicity of the trace: $\operatorname{Re}\Tr_m(X^*a_jY^*a_j)=\operatorname{Re}\Tr_m(Y^*a_jX^*a_j)$.
To check positivity, set $D_j:=c^{-1/2}Y^*a_jc^{1/2}$.
Then
\[
 |\Tr_m(D_j^2)|\le\Tr_m(D_j^*D_j)
      =\Tr_m(Y^*a_jca_j^*Yc^{-1}).
\]
The inequality is the Hilbert--Schmidt Cauchy--Schwarz inequality applied to $D_j^*$ and $D_j$.
Consequently,
\begin{equation}\label{eq:quadratic-lower-bound}
 B_{\varepsilon,c}(Y)\ge
           \varepsilon^2\Tr_m(Y^*Yc^{-1})>0\qquad(Y\ne0).
\end{equation}
Thus $\mathcal L_{\varepsilon,c}$ is invertible as a real-linear map on $M_m(\C)$.
Its unique solution $Y=Y_{\varepsilon,c}$ at right-hand side $a_0$ depends smoothly on $c$.
In particular, $\varepsilon=1$, $c=b$ proves the asserted invertibility of $\mathcal T_b$.

Define
\begin{equation}\label{eq:regularized-objective}
 \mathcal F_\varepsilon(c):=\log\det C-\log\det c
       +\Tr_m c-m+\operatorname{Re}\Tr_m(a_0^*Y_{\varepsilon,c}).
\end{equation}
Completing the square in the real inner product gives
\begin{equation}\label{eq:inner-maximum}
 \operatorname{Re}\Tr_m(a_0^*Y_{\varepsilon,c})
 =\max_Y\{2\operatorname{Re}\Tr_m(a_0^*Y)-B_{\varepsilon,c}(Y)\}
 \ge0.
\end{equation}
Hence
\[
 \mathcal F_\varepsilon(c)\ge
 m\log\varepsilon^2+\Tr_m c-\log\det c-m.
\]
Since $t-\log t\rightarrow+\infty$ as $t\downarrow0$ or $t\rightarrow\infty$, every sublevel set is contained in $\{\alpha 1_m\le c\le\beta 1_m\}$ for some $0<\alpha\le\beta<\infty$.
Continuity then shows that $\mathcal F_\varepsilon$ attains a global minimum in the positive cone.

\subsection{Critical points and the resolvent solution}
We now identify every critical point of $\mathcal F_\varepsilon$ through a real Dyson action on block matrices.
Put $J_{2m}:=\operatorname{diag}(1_m,-1_m)$ and define the real vector subspace
\[
 \mathcal S:=\{\mathscr R\in M_{2m}(\C):J_{2m}\mathscr R^*J_{2m}=-\mathscr R\}.
\]
Writing $\mathscr R$ in $m\times m$ blocks shows that $\mathcal S$ consists precisely of the matrices
\begin{equation}\label{eq:physical-block}
 \mathscr R_\varepsilon(P,Y,c)
   :=\begin{pmatrix}i\varepsilon P&Y\\Y^*&ic/\varepsilon\end{pmatrix},
 \qquad P=P^*,\quad c=c^*,\quad Y\in M_m(\C).
\end{equation}
Notice that $\mathcal S$ is closed under taking adjoints: if $J_{2m}X^*J_{2m}=-X$, then taking adjoints gives $J_{2m}(X^*)^*J_{2m}=-X^*$.

Let $\mathcal U_\varepsilon\subset\mathcal S$ be the open subset defined by $c>0$ and $M:=P+Yc^{-1}Y^*>0$.
The map $\Phi_\varepsilon:\{M>0\}\times M_m(\C)\times\{c>0\}\to\mathcal U_\varepsilon$ given by $\Phi_\varepsilon(M,Y,c):=\mathscr R_\varepsilon(M-Yc^{-1}Y^*,Y,c)$ is a smooth diffeomorphism onto $\mathcal U_\varepsilon$, with inverse $\mathscr R_\varepsilon(P,Y,c)\mapsto(P+Yc^{-1}Y^*,Y,c)$.
For $\mathscr R=\Phi_\varepsilon(M,Y,c)\in\mathcal U_\varepsilon$, the Schur complement of $ic/\varepsilon$ is $i\varepsilon P-Y(ic/\varepsilon)^{-1}Y^*=i\varepsilon M$, so $\det\mathscr R=(-1)^m\det M\det c\ne0$.
Hence every $\mathscr R\in\mathcal U_\varepsilon$ is invertible and satisfies $-\log|\det\mathscr R|=-\log\det M-\log\det c$.

On $\mathcal U_\varepsilon$, define the real Dyson action
\begin{equation}\label{eq:chiral-dyson-action}
 \Psi_\varepsilon(\mathscr R)
   :=-\log|\det\mathscr R|
     -\tfrac12\operatorname{Re}\Tr_{2m}(\Theta(\mathscr R)\mathscr R)
     +\operatorname{Re}\Tr_{2m}((A-i\varepsilon1_{2m})\mathscr R)
     -2m.
\end{equation}
Direct block multiplication with \eqref{eq:full-covariance} gives
\[
 \operatorname{Re}\Tr_{2m}((A-i\varepsilon1_{2m})\mathscr R)
   =2\operatorname{Re}\Tr_m(a_0^*Y)+\varepsilon^2\Tr_m P+\Tr_m c
\]
and
\[
 \tfrac12\operatorname{Re}\Tr_{2m}(\Theta(\mathscr R)\mathscr R)
   =-\Tr_m(P\eta(c))+\operatorname{Re}\Tr_m(Y^*\rho(Y^*)).
\]
Combining the $P$-terms into $\Tr_m(PC)$ and substituting $P=M-Yc^{-1}Y^*$ transforms $\widetilde\Psi_\varepsilon(M,Y,c):=\Psi_\varepsilon(\Phi_\varepsilon(M,Y,c))$ into the decoupled sum
\begin{equation}\label{eq:decoupled-action}
 \begin{split}
 \widetilde\Psi_\varepsilon(M,Y,c)
   ={}&(-\log\det M+\Tr_m(MC)-m)\\
      &+(-\log\det c+\Tr_m c-m)\\
      &+(2\operatorname{Re}\Tr_m(a_0^*Y)-B_{\varepsilon,c}(Y)).
 \end{split}
\end{equation}
For fixed $c>0$, the variables $M>0$ and $Y\in M_m(\C)$ are completely decoupled.
Setting $X:=C^{1/2}MC^{1/2}>0$ gives $-\log\det M+\Tr_m(MC)-m=\log\det C+(-\log\det X+\Tr_m X-m)\ge\log\det C$ by the scalar inequality $\lambda-1-\log\lambda\ge0$ on the eigenvalues of $X$, with unique minimizer $M=C^{-1}$.
By \eqref{eq:inner-maximum}, the unique maximizer over $Y$ is $Y=Y_{\varepsilon,c}$ with value $\operatorname{Re}\Tr_m(a_0^*Y_{\varepsilon,c})$.
Therefore, for every $c>0$,
\begin{equation}\label{eq:saddle-representation}
 \mathcal F_\varepsilon(c)
   =\min_{M>0}\max_{Y\in M_m(\C)}\widetilde\Psi_\varepsilon(M,Y,c)
   =\widetilde\Psi_\varepsilon(C^{-1},Y_{\varepsilon,c},c).
\end{equation}

Now fix any critical point $c>0$ of $\mathcal F_\varepsilon$, and set $Y:=Y_{\varepsilon,c}$,
\begin{equation}\label{eq:auxiliary-P}
 P:=C^{-1}-Yc^{-1}Y^*,
\end{equation}
and $\mathscr R:=\Phi_\varepsilon(C^{-1},Y,c)=\mathscr R_\varepsilon(P,Y,c)\in\mathcal U_\varepsilon$.
At $(C^{-1},Y,c)$, the partial derivatives $\partial_M\widetilde\Psi_\varepsilon$ and $\partial_Y\widetilde\Psi_\varepsilon$ vanish by interior extremality, and differentiating \eqref{eq:saddle-representation} by the chain rule gives $\partial_c\widetilde\Psi_\varepsilon=0$.
Because $\Phi_\varepsilon$ is a diffeomorphism onto the open subset $\mathcal U_\varepsilon\subset\mathcal S$, it follows that $d\Psi_\varepsilon(\mathscr R)[\delta\mathscr R]=0$ for every $\delta\mathscr R\in\mathcal S$.
Differentiating \eqref{eq:chiral-dyson-action} along $\mathscr R+t\,\delta\mathscr R$ and using the bilinear trace symmetry $\Tr_{2m}(\Theta(X)Z)=\Tr_{2m}(X\Theta(Z))$ yields
\[
 0=d\Psi_\varepsilon(\mathscr R)[\delta\mathscr R]
  =\operatorname{Re}\Tr_{2m}(\mathscr G\,\delta\mathscr R),
 \qquad
 \mathscr G:=-\mathscr R^{-1}-\Theta(\mathscr R)+A-i\varepsilon1_{2m}.
\]
Each term of $\mathscr G$ lies in $\mathcal S$: taking inverses in $J_{2m}\mathscr R^*J_{2m}=-\mathscr R$ gives $J_{2m}(\mathscr R^{-1})^*J_{2m}=-\mathscr R^{-1}$, the relations $A^*=A$, $B_j^*=B_j$, $J_{2m}AJ_{2m}=-A$ and $J_{2m}B_jJ_{2m}=-B_j$ give $J_{2m}A^*J_{2m}=-A$ and $J_{2m}\Theta(\mathscr R)^*J_{2m}=\sum_j(-B_j)(-\mathscr R)(-B_j)=-\Theta(\mathscr R)$, and $J_{2m}(-i\varepsilon1_{2m})^*J_{2m}=i\varepsilon1_{2m}$.
Hence $\mathscr G\in\mathcal S$, and therefore also $\mathscr G^*\in\mathcal S$.
Testing $\delta\mathscr R=\mathscr G^*$ gives $0=\operatorname{Re}\Tr_{2m}(\mathscr G\mathscr G^*)=\Tr_{2m}(\mathscr G\mathscr G^*)$, so $\mathscr G=0$, that is,
\begin{equation}\label{eq:critical-dyson}
 \mathscr R^{-1}=A-\Theta(\mathscr R)-i\varepsilon1_{2m}.
\end{equation}

We next prove that $P$ is positive definite.
The vanishing $c$-variation $\partial_c\widetilde\Psi_\varepsilon=0$ of \eqref{eq:decoupled-action} in every selfadjoint direction at fixed $(C^{-1},Y)$ gives
\begin{equation}\label{eq:regularized-critical}
 c^{-1}=1_m+\eta^*(P)+c^{-1}Y^*CYc^{-1}.
\end{equation}
Indeed, in a selfadjoint direction $k$, the terms involving the derivative of $C$ combine to $\Tr_m(\eta^*(P)k)$, and the derivative of $c^{-1}$ in the quadratic form contributes $\Tr_m(c^{-1}Y^*CYc^{-1}k)$.
Set
\[
 U:=C^{1/2}Yc^{-1/2},\qquad
 \Phi(x):=C^{-1/2}\eta(c^{1/2}xc^{1/2})C^{-1/2}.
\]
Then $P=C^{-1/2}(1_m-UU^*)C^{-1/2}$, the linear map $\Phi$ is positive and satisfies
\begin{equation}\label{eq:sign-fixed-point}
 \Phi(1_m)=1_m-\varepsilon^2C^{-1}\le1_m,
\end{equation}
and conjugating \eqref{eq:regularized-critical} by $c^{1/2}$ gives $1_m-U^*U=c+\Phi^*(1_m-UU^*)$, equivalently
\[
 U^*U-1_m=-c+\Phi^*(UU^*-1_m).
\]
Let $e:=\mathbf{1}_{[0,\infty)}(U^*U-1_m)$ be the spectral projection of the selfadjoint matrix $U^*U-1_m$ for the closed half-line $[0,\infty)$, and write $X_+:=\tfrac12(|X|+X)$ for the positive part of a selfadjoint matrix $X$.
Then $e(U^*U-1_m)=(U^*U-1_m)_+$, $UU^*-1_m\le(UU^*-1_m)_+$, and positivity of $\Phi$ together with $0\le e\le1_m$ and \eqref{eq:sign-fixed-point} gives $0\le\Phi(e)\le\Phi(1_m)\le1_m$.
Multiplying the displayed identity by $e$ and taking the trace yields
\[
 \begin{split}
 \Tr_m((U^*U-1_m)_+)
   &=-\Tr_m(ec)+\Tr_m(\Phi(e)(UU^*-1_m))\\
   &\le-\Tr_m(ec)+\Tr_m(\Phi(e)(UU^*-1_m)_+)\\
   &\le-\Tr_m(ec)+\Tr_m((UU^*-1_m)_+).
 \end{split}
\]
Because $U$ is square, $U^*U$ and $UU^*$ have the same eigenvalues with multiplicities, so $\Tr_m((U^*U-1_m)_+)=\Tr_m((UU^*-1_m)_+)$.
Cancelling this finite nonnegative quantity gives $\Tr_m(c^{1/2}ec^{1/2})=\Tr_m(ec)\le0$, forcing $e=0$.
Every eigenvalue of $U^*U-1_m$ is therefore strictly negative, so $U^*U<1_m$, hence $UU^*<1_m$ and $P>0$.

Since $P>0$ and $c>0$, we have $\operatorname{Im}\mathscr R=\operatorname{diag}(\varepsilon P,c/\varepsilon)>0$, so by \eqref{eq:critical-dyson}, $-\mathscr R$ is the unique resolvent solution of \eqref{eq:dyson-general} at $i\varepsilon$.
Thus $\mathscr R=E_{2m}((\mathscr H-i\varepsilon1_{2m})^{-1})$.
The operator block inverse yields
\begin{equation}\label{eq:regularized-optimizer}
 \begin{split}
 P_\varepsilon&=E_m((SS^*+\varepsilon^21_m)^{-1}),\\
 Y_\varepsilon&=E_m((SS^*+\varepsilon^21_m)^{-1}S),\\
 c_\varepsilon&=\varepsilon^2E_m((S^*S+\varepsilon^21_m)^{-1}).
 \end{split}
\end{equation}
Every critical point therefore has the same $c=c_\varepsilon$.
Since a minimum exists, $c_\varepsilon$ is the unique minimizer and the unique critical point of $\mathcal F_\varepsilon$.

\subsection{The minimum value and removal of regularization}
Evaluate \eqref{eq:chiral-dyson-action} and \eqref{eq:critical-dyson} at the unique minimizer \eqref{eq:regularized-optimizer}.
Multiplying \eqref{eq:critical-dyson} on the right by $\mathscr R$ and taking the real part of the trace gives
\[
 \operatorname{Re}\Tr_{2m}((A-i\varepsilon1_{2m})\mathscr R)-2m
   =\operatorname{Re}\Tr_{2m}(\Theta(\mathscr R)\mathscr R).
\]
Substituting this identity into \eqref{eq:chiral-dyson-action} and applying \eqref{eq:saddle-representation} and \eqref{eq:regularized-primitive} to $G_\varepsilon=-\mathscr R$ immediately proves
\begin{equation}\label{eq:regularized-minimum}
 \begin{split}
 \min_{c>0}\mathcal F_\varepsilon(c)
   &=\mathcal F_\varepsilon(c_\varepsilon)
    =\Psi_\varepsilon(\mathscr R)\\
   &=-\log|\det\mathscr R|
     +\tfrac12\operatorname{Re}\Tr_{2m}(\Theta(\mathscr R)\mathscr R)
    =2m\log\Delta_\varepsilon(S).
 \end{split}
\end{equation}

The substitution $c=\varepsilon^2b$ is a bijection of the positive cone.
It gives $C=\varepsilon^2H_b$ and $\mathcal L_{\varepsilon,c}=\mathcal T_b$, hence
\begin{equation}\label{eq:scaled-minimum}
 2m\log\Delta_\varepsilon(S)
      =\min_{b>0}\{\mathcal V(b)+\varepsilon^2\Tr_m b\}.
\end{equation}
Let $\alpha:=\inf_{b>0}\mathcal V(b)\in[-\infty,\infty)$.
The right-hand side is at least $\alpha$.
For each fixed $b>0$ it is at most $\mathcal V(b)+\varepsilon^2\Tr_m b$, so its upper limit as $\varepsilon\downarrow0$ is at most $\mathcal V(b)$.
Taking the infimum over fixed trials proves convergence to $\alpha$, also when $\alpha=-\infty$.
Since the left-hand side decreases to $2m\log\Delta(S)$, we obtain $2m\log\Delta(S)=\inf_{b>0}\mathcal V(b)$.
Exponentiating proves \eqref{eq:main-determinant}.

\subsection{A critical point forces bounded invertibility}
Suppose now that $b>0$ is a critical point of $\mathcal V$.
Write $H:=1_m+\eta(b)$, $Y:=Z_b$, and $P:=H^{-1}-Yb^{-1}Y^*$.
The same differentiation as above, with the term $\Tr_m c$ absent, gives
\begin{equation}\label{eq:unregularized-critical}
 b^{-1}=\eta^*(P)+b^{-1}Y^*HYb^{-1}.
\end{equation}
Set $U:=H^{1/2}Yb^{-1/2}$, $K:=1_m-U^*U$, $W:=1_m-UU^*$, and $\Phi(x):=H^{-1/2}\eta(b^{1/2}xb^{1/2})H^{-1/2}$.
Then $P=H^{-1/2}WH^{-1/2}$, conjugating \eqref{eq:unregularized-critical} by $b^{1/2}$ gives $K=\Phi^*(W)$, and because $H\ge1_m$,
\[
 \Phi(1_m)=1_m-H^{-1}\le(1-\delta)1_m,
 \qquad \delta:=\|H\|^{-1}\in(0,1].
\]
Let $e_+:=\mathbf{1}_{(0,\infty)}(K)$ and $e_-:=\mathbf{1}_{(0,\infty)}(-K)$, so that $(e_+-e_-)K=|K|$ and $-1_m\le e_+-e_-\le1_m$.
Positivity of $\Phi$ gives $-(1-\delta)1_m\le-\Phi(1_m)\le\Phi(e_+-e_-)\le\Phi(1_m)\le(1-\delta)1_m$, hence $\|\Phi(e_+-e_-)\|\le1-\delta$.
Writing $W=W_+-W_-$ with $W_\pm\ge0$ and $|W|=W_++W_-$, testing $K=\Phi^*(W)$ against $e_+-e_-$ yields
\[
 \Tr_m|K|
   =\Tr_m\bigl(\Phi(e_+-e_-)W\bigr)
   \le\|\Phi(e_+-e_-)\|\Tr_m|W|
   \le(1-\delta)\Tr_m|W|.
\]
Because $U$ is square, $U^*U$ and $UU^*$ have the same eigenvalues with multiplicities, so $K$ and $W$ are isospectral and $\Tr_m|W|=\Tr_m|K|$.
Since $\delta>0$, this forces $\Tr_m|K|=0$, hence $K=0$.
Consequently $U$ is unitary, $W=0$, $P=0$, and $Y=H^{-1/2}Ub^{1/2}$ is invertible.
We have proved
\begin{equation}\label{eq:boundary-identities}
 b=Y^*(1_m+\eta(b))Y,\qquad
 a_0=Y^{-*}+\rho(Y^*),
\end{equation}
where $Y^{-*}:=(Y^*)^{-1}$.

We now construct an explicit bounded inverse of $S$ on the full Fock space and identify $Y$ and $b$ from its vacuum coefficients.
Set $x_j:=a_jY^*$ ($1\le j\le n$) and define the positive linear map $\Psi(x):=\sum_{j=1}^n x_jxx_j^*$ on $M_m(\C)$, with Hilbert--Schmidt adjoint $\Psi^*(x)=\sum_{j=1}^n x_j^*xx_j$.
Multiplying the second identity of \eqref{eq:boundary-identities} on the right by $Y^*$ gives $a_0Y^*=1_m+\sum_{j=1}^n x_j^2$, while the first gives
\[
 \Psi(H)=\sum_{j=1}^n a_j(Y^*HY)a_j^*=\eta(b)=H-1_m.
\]
Because $H=1_m+\eta(b)\ge1_m$, we have $1_m\le H\le\|H\|1_m$, so setting $\theta:=1-\delta=1-\|H\|^{-1}\in[0,1)$ yields $\Psi(H)=H-1_m\le\theta H$.
By positivity of $\Psi$ and induction on $k\ge0$ (with $0^0:=1$ when $\theta=0$), we obtain $0\le\Psi^k(H)\le\theta^kH$, and hence
\begin{equation}\label{eq:fock-psi-decay}
 0\le\Psi^k(1_m)\le\Psi^k(H)\le\theta^kH
 \qquad (k\ge0).
\end{equation}
Telescoping $1_m=H-\Psi(H)$ gives $\sum_{k=0}^N\Psi^k(1_m)=H-\Psi^{N+1}(H)\rightarrow H$ in norm as $N\rightarrow\infty$, so
\begin{equation}\label{eq:fock-psi-sum}
 \sum_{k=0}^\infty\Psi^k(1_m)=H.
\end{equation}

Let $\mathcal N:=W^*(s_1,\ldots,s_n)\subseteq\M$.
Consider the full Fock space $\mathcal F:=\C\Omega\oplus\bigoplus_{k\ge1}(\C^n)^{\otimes k}$ with orthonormal basis $e_1,\ldots,e_n$ of $\C^n$, vacuum vector $\Omega$, and left creation operators $\ell_j\in\mathcal B(\mathcal F)$ acting by $\ell_j\Omega:=e_j$ and $\ell_j\xi:=e_j\otimes\xi$ on $(\C^n)^{\otimes k}$ ($k\ge1$), so that $\ell_j^*\ell_k=\delta_{jk}I$ and $\ell_j^*\Omega=0$.
The operators $s_j^{\mathcal F}:=\ell_j+\ell_j^*$ have the joint semicircular distribution of $s_1,\ldots,s_n$ in the vacuum state, and the vacuum vector is cyclic for $\mathcal N_{\mathcal F}:=W^*(s_1^{\mathcal F},\ldots,s_n^{\mathcal F})$; see \cite[Section 2.1, pp.~3--5]{Miy22}.
Since $\tau|_{\mathcal N}$ is faithful and normal, the map sending $p(s_1,\ldots,s_n)$ to $p(s_1^{\mathcal F},\ldots,s_n^{\mathcal F})\Omega$ extends to a unitary from $L^2(\mathcal N,\tau)$ onto $\mathcal F$, implementing a faithful normal $*$-isomorphism $\pi:\mathcal N\xrightarrow{\sim}\mathcal N_{\mathcal F}\subseteq\mathcal B(\mathcal F)$ with $\pi(s_j)=\ell_j+\ell_j^*$ and $\tau(x)=\langle\Omega,\pi(x)\Omega\rangle$ for all $x\in\mathcal N$.

Write $\pi_m:=\id_{M_m(\C)}\otimes\pi$, and define operators on $\C^m\otimes\mathcal F$ by
\[
 A_{\rm ann}:=\sum_{j=1}^n x_j\otimes\ell_j^*,\qquad
 A_{\rm cr}:=\sum_{j=1}^n x_j\otimes\ell_j,\qquad
 F_1:=1_m\otimes I+A_{\rm ann},\qquad
 F_2:=1_m\otimes I+A_{\rm cr}.
\]
Using $\ell_j^*\ell_k=\delta_{jk}I$ and $a_0Y^*=1_m+\sum_j x_j^2$, direct expansion gives the exact factorization
\begin{equation}\label{eq:fock-factorization}
 F_1F_2
   =\Bigl(1_m+\sum_{j=1}^n x_j^2\Bigr)\otimes I
    +\sum_{j=1}^n x_j\otimes(\ell_j^*+\ell_j)
   =\pi_m(S)(Y^*\otimes I).
\end{equation}
Since $A_{\rm ann}^*=\sum_{j=1}^n x_j^*\otimes\ell_j$ and $A_{\rm cr}^*=\sum_{j=1}^n x_j^*\otimes\ell_j^*$, the relation $\ell_i^*\ell_j=\delta_{ij}I$ gives $A_{\rm ann}(x\otimes I)A_{\rm ann}^*=\Psi(x)\otimes I$ and $A_{\rm cr}^*(x\otimes I)A_{\rm cr}=\Psi^*(x)\otimes I$ for every $x\in M_m(\C)$.
By induction on $k\ge0$,
\begin{equation}\label{eq:fock-powers}
 A_{\rm ann}^k(A_{\rm ann}^*)^k=\Psi^k(1_m)\otimes I,\qquad
 (A_{\rm cr}^*)^kA_{\rm cr}^k=(\Psi^*)^k(1_m)\otimes I.
\end{equation}
Applying the $C^*$-norm identity to \eqref{eq:fock-powers} and using \eqref{eq:fock-psi-decay} gives $\|A_{\rm ann}^k\|^2=\|\Psi^k(1_m)\|\le\theta^k\|H\|$.
Moreover, $(\Psi^*)^k(1_m)\ge0$, so its operator norm is at most its trace, and trace duality $(\Psi^*)^k=(\Psi^k)^*$ with \eqref{eq:fock-powers} and \eqref{eq:fock-psi-decay} yields
\[
 \|A_{\rm cr}^k\|^2
   =\|(\Psi^*)^k(1_m)\|
   \le\Tr_m\bigl((\Psi^*)^k(1_m)\bigr)
   =\Tr_m\bigl(\Psi^k(1_m)\bigr)
   \le\theta^k\Tr_m H.
\]
Hence $\|A_{\rm ann}^k\|\le\theta^{k/2}\|H\|^{1/2}$ and $\|A_{\rm cr}^k\|\le\theta^{k/2}(\Tr_m H)^{1/2}$ for all $k\ge0$.
Since $\theta^{1/2}<1$, both series $\sum_{k=0}^\infty(-1)^kA_{\rm ann}^k$ and $\sum_{k=0}^\infty(-1)^kA_{\rm cr}^k$ converge absolutely in operator norm in $\mathcal B(\C^m\otimes\mathcal F)$.
For either operator $B\in\{A_{\rm ann},A_{\rm cr}\}$, the partial sums $T_N:=\sum_{k=0}^N(-1)^kB^k$ satisfy $(1_m\otimes I+B)T_N=T_N(1_m\otimes I+B)=1_m\otimes I+(-1)^NB^{N+1}\rightarrow1_m\otimes I$ in norm, so $F_1$ and $F_2$ are invertible in $\mathcal B(\C^m\otimes\mathcal F)$ with absolutely norm-convergent inverses $F_1^{-1}=\sum_{k=0}^\infty(-1)^kA_{\rm ann}^k$ and $F_2^{-1}=\sum_{k=0}^\infty(-1)^kA_{\rm cr}^k$.

By \eqref{eq:fock-factorization} and invertibility of $Y$, $\pi_m(S)$ is boundedly invertible in $\mathcal B(\C^m\otimes\mathcal F)$ with
\begin{equation}\label{eq:fock-inverse}
 \pi_m(S)^{-1}=(Y^*\otimes I)F_2^{-1}F_1^{-1}.
\end{equation}
Because $M_m(\mathcal N_{\mathcal F})$ is a unital $C^*$-subalgebra of $\mathcal B(\C^m\otimes\mathcal F)$, it is inverse-closed there, so $\pi_m(S)^{-1}\in M_m(\mathcal N_{\mathcal F})$ and $S^{-1}\in M_m(\mathcal N)\subseteq M_m(\M)$.

Moreover, $\langle u,E_m(T)v\rangle=\langle u\otimes\Omega,\pi_m(T)(v\otimes\Omega)\rangle$ for all $T\in M_m(\mathcal N)$ and $u,v\in\C^m$.
Since $\ell_j^*\Omega=0$, we have $F_1^{-1}(v\otimes\Omega)=v\otimes\Omega$, while every $k\ge1$ term of $F_2^{-1}(v\otimes\Omega)$ lies in $\C^m\otimes(\C^n)^{\otimes k}$ and is orthogonal to $\C^m\otimes\Omega$.
Thus \eqref{eq:fock-inverse} gives $\langle u,E_m(S^{-1})v\rangle=\langle u,Y^*v\rangle$, so $Y=E_m((S^*)^{-1})$.
Taking adjoints in \eqref{eq:fock-inverse} yields $\pi_m((S^*)^{-1})=(F_1^{-1})^*(F_2^{-1})^*(Y\otimes I)$.
Here $(F_2^{-1})^*(Yv\otimes\Omega)=Yv\otimes\Omega$ because $A_{\rm cr}^*=\sum_{j=1}^n x_j^*\otimes\ell_j^*$ annihilates $\C^m\otimes\Omega$, and the norm-convergent expansion of $(F_1^{-1})^*$ gives
\[
 \pi_m((S^*)^{-1})(v\otimes\Omega)
   =\sum_{k=0}^\infty(-1)^k(A_{\rm ann}^*)^k(Yv\otimes\Omega).
\]
Since $A_{\rm ann}^*=\sum_{j=1}^n x_j^*\otimes\ell_j$ raises the tensor degree by one, the $k$-th summand lies in $\C^m\otimes(\C^n)^{\otimes k}$ (with $(\C^n)^{\otimes0}:=\C\Omega$), and these subspaces are pairwise orthogonal for distinct $k\ge0$.
Using $(S^*S)^{-1}=((S^*)^{-1})^*(S^*)^{-1}$, norm convergence, orthogonality of the levels, \eqref{eq:fock-powers}, \eqref{eq:fock-psi-sum} and \eqref{eq:boundary-identities} yields
\[
 \begin{split}
 \langle u,E_m((S^*S)^{-1})v\rangle
   &=\langle\pi_m((S^*)^{-1})(u\otimes\Omega),\,\pi_m((S^*)^{-1})(v\otimes\Omega)\rangle\\
   &=\sum_{k=0}^\infty
     \langle(A_{\rm ann}^*)^k(Yu\otimes\Omega),\,(A_{\rm ann}^*)^k(Yv\otimes\Omega)\rangle\\
   &=\sum_{k=0}^\infty
     \langle Yu\otimes\Omega,\,A_{\rm ann}^k(A_{\rm ann}^*)^k(Yv\otimes\Omega)\rangle\\
   &=\Bigl\langle u,\,Y^*\Bigl(\sum_{k=0}^\infty\Psi^k(1_m)\Bigr)Yv\Bigr\rangle
    =\langle u,Y^*HYv\rangle
    =\langle u,bv\rangle.
 \end{split}
\]
Therefore every critical point satisfies $Y=E_m((S^*)^{-1})$ and $b=E_m((S^*S)^{-1})$.

\subsection{Attainment and the unique minimizer}
Conversely, suppose that $S$ is boundedly invertible.
The minimizing trial in \eqref{eq:scaled-minimum} is
\[
 b_\varepsilon=E_m((S^*S+\varepsilon^21_m)^{-1}).
\]
Norm continuity of inversion in a spectral gap gives
\[
 b_\varepsilon\rightarrow b_*=E_m((S^*S)^{-1})>0,
 \qquad Y_\varepsilon\rightarrow E_m((S^*)^{-1}).
\]
The matrices $b_\varepsilon$ stay bounded, so $\varepsilon^2\Tr_m b_\varepsilon\rightarrow0$.
Passing to the limit in \eqref{eq:scaled-minimum} and using continuity of $\mathcal V$ shows that $b_*$ attains its infimum.
Continuity of $\mathcal T_b^{-1}(a_0)$ gives $Z_{b_*}=E_m((S^*)^{-1})$.

Every attained minimum lies in the open positive cone and is a critical point of the smooth real function $\mathcal V$.
The expression inside the infimum in \eqref{eq:main-determinant} is $\exp((\mathcal V(b)+m)/(2m))$, so it has exactly the same minimizers and critical points as $\mathcal V$.
The preceding subsection has shown that every critical point forces bounded invertibility of $S$ and uniquely satisfies $b=E_m((S^*S)^{-1})$ and $Z_b=E_m((S^*)^{-1})$.
This proves all equivalences and the uniqueness assertion in Theorem~\ref{thm:main}.

\begin{remark}[Capacity and attainment]\label{rem:capacity-attainment}
Attainment of homogeneous capacity is related to exact operator scaling \cite[Theorem 4.7]{Gur04}, and is a different question from attainment in Theorem~\ref{thm:main}.
For $m=1$, $a_0=0$ and $\eta(b)=b$, the homogeneous quotient $\eta(b)/b$ is identically one, whereas $(1+\eta(b))/b=1+1/b$ reaches its infimum only as $b\rightarrow\infty$.
The corresponding standard semicircular element is not invertible.
\end{remark}

%% file: sections/imaginary-hs.tex
\section{Imaginary constant terms and the strict Hilbert--Schmidt formula}
\label{sec:imaginary-hs}

Throughout this section $a_j=a_j^*$ for $1\le j\le n$.
We write
\[
 T:=\sum_j a_j\otimes s_j=T^*,\qquad
 \eta(x)=\sum_j a_jxa_j,\qquad S=a_0+T.
\]
For the formula for $S=a_0+T$, we also assume $a_0=a_0^*$.
The same positive-cone minimization will give a formula for $T-iD$, with $D>0$, and supply the global comparison needed for a strict Hilbert--Schmidt formula for $S$.

\subsection{A positive-cone minimum}
For $D>0$ and $b>0$, define
\begin{equation}\label{eq:imaginary-action}
 J_D(b):=-\log\det b+\Tr_m(Db)+\tfrac12\Tr_m(b\eta(b)).
\end{equation}
All traces here are unnormalized.

\begin{lemma}\label{lem:imaginary-minimum}
The function $J_D$ has a unique minimizer on the positive definite cone.
This minimizer is its only critical point and satisfies
\begin{equation}\label{eq:imaginary-critical}
 b^{-1}=D+\eta(b).
\end{equation}
\end{lemma}
\begin{proof}
If $D\ge\delta1_m$, then
\[
 J_D(b)\ge\sum_{k=1}^m(-\log\lambda_k+\delta\lambda_k),
\]
where $\lambda_k>0$ are the eigenvalues of $b$.
Indeed, $\Tr_m(ba_jba_j)=\Tr_m((b^{1/2}a_jb^{1/2})^2)\ge0$.
Each scalar summand is bounded below and tends to infinity at both ends of $(0,\infty)$.
Every sublevel set is therefore contained in a compact subset of the positive definite cone, and a minimum exists.

To see uniqueness, join two positive matrices by $b(t):=b_0^{1/2}e^{tx}b_0^{1/2}$, where $x=x^*$.
In a basis diagonalizing $x$, write its eigenvalues as $x_k$, and set $d:=b_0^{1/2}Db_0^{1/2}>0$, $c_j:=b_0^{1/2}a_jb_0^{1/2}=c_j^*$.
Then
\[
 \Tr_m(Db(t))=\sum_k d_{kk}e^{tx_k},\qquad
 \Tr_m(b(t)a_jb(t)a_j)=\sum_{k,l}|(c_j)_{kl}|^2e^{t(x_k+x_l)}.
\]
The second expressions are convex in $t$, the first is strictly convex if $x\ne0$, and $-\log\det b(t)$ is affine.
Thus $J_D$ is strictly convex along every nonconstant such path.
Finally, symmetry of $\eta$ for the trace pairing gives
\[
 dJ_D(b)[x]=\Tr_m((-b^{-1}+D+\eta(b))x),\qquad x=x^*.
\]
This proves the critical-point equation.
A critical point minimizes along each of these paths, which join it to every positive matrix, so it is the unique global minimizer.
\end{proof}

The lemma also applies to any completely positive map that is selfadjoint on Hilbert--Schmidt space.
To verify this assertion, start with a Kraus representation $\Psi(x)=\sum_j k_jxk_j^*$ and write $k_j=u_j+iv_j$ with $u_j,v_j$ selfadjoint.
Since $\Psi=\Psi^*$,
\[
 \Psi(x)=\tfrac12\sum_j(k_jxk_j^*+k_j^*xk_j)
        =\sum_j(u_jxu_j+v_jxv_j).
\]
Thus $\Psi$ has the selfadjoint coefficient representation used in the proof.
Complete positivity here does not mean positivity as a Hilbert--Schmidt operator: for $a_1=\operatorname{diag}(1,-1)$, the map $x\mapsto a_1xa_1$ sends every selfadjoint off-diagonal matrix $x$ to $-x$.
The path argument is needed precisely because ordinary linear convexity of $J_D$ can fail.

\begin{remark}[Positive matrix equations and geodesic convexity]
\label{rem:positive-cone-context}
Equation~\eqref{eq:imaginary-critical} is a positive matrix equation of the form studied by Helton, Rashidi Far and Speicher \cite[Theorem 2.1]{HRFS07}; their result gives existence, uniqueness and a convergent fixed-point iteration.
Under Hilbert--Schmidt selfadjointness of $\eta$, Lemma~\ref{lem:imaginary-minimum} also identifies its solution as a minimizer.
The paths used in the proof are the positive-definite geodesics in \cite[Section 2, equation (2.2)]{SH15}.
Thus the proof establishes strict geodesic convexity of $J_D$, meaning strict convexity along each nonconstant such path.
\end{remark}

\begin{proposition}[Imaginary constant term]\label{prop:imaginary-drift}
For every $D>0$,
\begin{equation}\label{eq:imaginary-determinant}
 \Delta(T-iD)=\exp\left(\frac{\min_{b>0}J_D(b)-m}{m}\right).
\end{equation}
The minimizer is unique and satisfies \eqref{eq:imaginary-critical}.
\end{proposition}
\begin{proof}
First let $D=1_m$.
The expected resolvent $G:=E_m((i1_m-T)^{-1})$ is purely imaginary, because $T$ and $-T$ have the same matrix-valued distribution.
Its imaginary part is strictly negative, so $G=-ib$ with $b>0$.
The Dyson equation gives $b^{-1}=1_m+\eta(b)$, and \eqref{eq:selfadjoint-potential} gives
\[
 \log\Delta(T-i1_m)
   =-\frac1m\log\det b-\frac1{2m}\Tr_m(b\eta(b)).
\]
The trace identity $m=\Tr_m b+\Tr_m(b\eta(b))$ identifies this value with $(J_{1_m}(b)-m)/m$.
Lemma~\ref{lem:imaginary-minimum} identifies $b$ as the unique minimizer.

For general $D$, put $T':=D^{-1/2}TD^{-1/2}$ and $\eta'(x):=\sum_j(D^{-1/2}a_jD^{-1/2})x(D^{-1/2}a_jD^{-1/2})$.
The congruence $T-iD=D^{1/2}(T'-i1_m)D^{1/2}$ and determinant multiplicativity give
\[
 \log\Delta(T-iD)=\frac1m\log\det D+\log\Delta(T'-i1_m).
\]
The positive-cone bijection $c:=D^{1/2}bD^{1/2}$ satisfies $J_{1_m}^{\eta'}(c)=J_D^\eta(b)-\log\det D$.
This reduces the assertion to the case already proved.
\end{proof}

Letting $D=\varepsilon1_m$ tend to zero in Proposition~\ref{prop:imaginary-drift} gives a formula for $T$.
Put $J_0(b):=-\log\det b+\tfrac12\Tr_m(b\eta(b))$.
Then
\begin{equation}\label{eq:imaginary-zero}
 \Delta(T)=\exp\left(\frac{\inf_{b>0}J_0(b)-m}{m}\right),
 \qquad
 \Cap(\eta)=\exp\left(2\inf_{b>0}J_0(b)-m\right).
\end{equation}
The convention is $\exp(-\infty)=0$, and no attainment is asserted.
Indeed, $J_{\varepsilon1_m}(b)=J_0(b)+\varepsilon\Tr_m b$, and testing each fixed $b$ shows that its infima decrease to $\inf J_0$.
On the operator side, $\log\Delta(T-i\varepsilon1_m) =\frac12\varphi_m\log(T^2+\varepsilon^21_m)$ decreases to $\log\Delta(T)$.
This proves the first equality.
The second follows from the zero-mean case of Theorem~\ref{thm:main}, which recovers the capacity identity in \cite[Theorem 1.2]{MS24}.

Scaling $b=tc$, with $\det c=1$, also gives
\begin{equation}\label{eq:imaginary-homogeneous-capacity}
 \Cap(\eta)=\inf_{b>0}
   \frac{\bigl(\Tr_m(b\eta(b))/m\bigr)^m}{(\det b)^2}.
\end{equation}
For $\beta:=\Tr_m(c\eta(c))>0$, the minimum of $-m\log t+t^2\beta/2$ is $m/2+(m/2)\log(\beta/m)$; if $\beta=0$, its infimum is $-\infty$.
This proves \eqref{eq:imaginary-homogeneous-capacity}.

\begin{remark}[Capacity and common congruences]\label{rem:capacity-congruence}
For selfadjoint coefficients, \eqref{eq:imaginary-homogeneous-capacity} can be written as
\[
 m\Cap(\eta)^{1/m}
 =\inf_{\substack{c>0\\\det c=1}}
       \sum_j\|c^{1/2}a_jc^{1/2}\|_{\rm HS}^2.
\]
This expresses capacity through an infimum over common positive congruences of the coefficient matrices.
It is related to the capacity and norm minimizations in operator scaling \cite{AZGL+18}, where independent left and right changes of basis are allowed.
Here selfadjointness permits the same positive factor on both sides; the displayed identity follows directly from \eqref{eq:imaginary-homogeneous-capacity}.
\end{remark}

\subsection{The strict Hilbert--Schmidt formula}
We now prove Proposition~\ref{prop:hs-formula}.
The domain $\mathcal B_\eta$ in \eqref{eq:hs-domain} is nonempty, since large scalar multiples of $1_m$ belong to it.
The change of variables in Lemma~\ref{lem:hs-coordinates} matches the determinant factors, but not generally the quadratic corrections.
The pointwise comparison in Proposition~\ref{prop:hs-comparison} bounds the Hilbert--Schmidt infimum above by the general infimum, while the global bound in Lemma~\ref{lem:hs-global} yields the reverse inequality.

\begin{remark}[The strict domain]\label{rem:hs-strict-domain}
Speicher's public discussion \cite{Spe26} displays the affine determinant proposal and attributes both the proposal and a claimed proof to ChatGPT.
The post gives neither a proof nor a proof link.
Its displayed nonstrict domain can leave the inverse in the proposed expression undefined.
For example, take $a_1=\operatorname{diag}(1,-1)$ and $c=1_2$.
Then $\mathcal C_c-\eta\ge0$, but $\mathcal C_c+\eta$ vanishes on off-diagonal matrices.
Proposition~\ref{prop:hs-formula} uses strict positivity of $\mathcal C_c-\eta$ as a Hilbert--Schmidt operator, which guarantees that the inverse exists.
Kargin \cite[Section 1 and Theorem 8.1]{Kar26} instead retains the closed feasible set $\{c>0:\mathcal C_c-\eta\ge0\}$ and replaces the inverse term $\frac1{2m}\Tr_m(a_0(\mathcal C_c+\eta)^{-1}(a_0))$ by the extended-valued supremum $\frac1m\sup_{u=u^*}\{\Tr_m(a_0u)-\tfrac12\Tr_m(u(\mathcal C_c+\eta)(u))\}$, which can equal $+\infty$ at boundary points.
The attribution to \cite{Spe26} concerns the candidate expression; the argument below proves its strict-domain version.
\end{remark}

To compare the expressions in \eqref{eq:main-determinant} and \eqref{eq:hs-determinant}, we first parameterize $\mathcal B_\eta$ by positive definite matrices.

\begin{lemma}[Positive coordinates for the strict domain]
\label{lem:hs-coordinates}
For $b>0$, put $H_b:=1_m+\eta(b)$ and
\begin{equation}\label{eq:hs-balanced-scale}
 c_b:=b^{-1/2}(b^{1/2}H_bb^{1/2})^{1/2}b^{-1/2}.
\end{equation}
Then $b\mapsto c_b$ is a bijection from the positive definite cone onto $\mathcal B_\eta$, with inverse $b_c:=(\mathcal C_c-\eta)^{-1}(1_m)$.
Moreover,
\begin{equation}\label{eq:hs-determinant-factor}
 c_bbc_b=1_m+\eta(b),\qquad
 2\log\det c_b=\log\det H_b-\log\det b.
\end{equation}
\end{lemma}
\begin{proof}
For $c>0$, set $\Psi:=\mathcal C_{c^{-1/2}}\eta\mathcal C_{c^{-1/2}}$.
It is completely positive and Hilbert--Schmidt selfadjoint.
If $c\in\mathcal B_\eta$, congruence gives $\id-\Psi>0$.
For a selfadjoint eigenmatrix $x$ of $\Psi$, positivity gives
\[
 |\Tr_m(x\Psi(x))|\le\Tr_m(|x|\Psi(|x|))
       \le\lambda_{\max}(\Psi)\Tr_m(x^2).
\]
The first inequality follows by expanding $x=x_+-x_-$; the diagonal and mixed traces are all nonnegative.
Every eigenvalue has a nonzero selfadjoint eigenmatrix, since $\Psi$ preserves adjoints.
Consequently $\|\Psi\|_{2\to2}=\lambda_{\max}(\Psi)<1$.
Both $\id-\Psi$ and $\id+\Psi$ are therefore positive definite.
The Neumann series for $(\id-\Psi)^{-1}$ is completely positive, and its zeroth term shows that
\[
 b_c=c^{-1/2}(\id-\Psi)^{-1}(c^{-1})c^{-1/2}>0.
\]
This also proves the invertibility of $\mathcal C_c+\eta$ claimed in Proposition~\ref{prop:hs-formula}.

Conversely, if $cbc-\eta(b)=1_m$ with $b>0$, then $p:=c^{1/2}bc^{1/2}$ satisfies $p-\Psi(p)=c^{-1}>0$.
The positive-map estimate of Section~\ref{subsec:gap-tools} gives $r(\Psi)<1$.
Selfadjointness gives $\id-\Psi>0$, hence $c\in\mathcal B_\eta$.
Finally, $cbc=H_b$ has the unique positive solution \eqref{eq:hs-balanced-scale}, by uniqueness of the positive square root of $b^{1/2}H_bb^{1/2}$.
This proves both compositions and the determinant identity.
\end{proof}

The matrix in \eqref{eq:hs-balanced-scale} is the geometric mean $c_b=b^{-1}\#H_b$: for $A,B>0$, $A\#B$ is the unique positive solution of $XA^{-1}X=B$; see \cite[Section 2]{BJL19}.
This identifies the explicit positive solution, while the positive-map argument above proves the bijection with the strict domain.

Write $h_b:=(\mathcal C_{c_b}+\eta)^{-1}(a_0)$ and retain $Z_b=\mathcal T_b^{-1}(a_0)$ from Theorem~\ref{thm:main}; here $\rho=\eta$.
Define
\begin{equation}\label{eq:hs-energies}
 q_{\rm HS}(b):=\Tr_m(a_0h_b),\qquad
 q_{\rm gen}(b):=\operatorname{Re}\Tr_m(a_0Z_b).
\end{equation}
Define
\begin{equation}\label{eq:hs-objectives}
 \begin{split}
 \Phi_{\rm HS}(c)&:=\frac{2\log\det c-m+
             \Tr_m(a_0(\mathcal C_c+\eta)^{-1}(a_0))}{2m},\\
 \Phi_{\rm gen}(b)&:=\frac{\mathcal V(b)}{2m}.
 \end{split}
\end{equation}

\begin{proposition}[Comparison of the corrections]\label{prop:hs-comparison}
For every $b>0$,
\begin{equation}\label{eq:hs-energy-order}
 0\le q_{\rm HS}(b)\le q_{\rm gen}(b),\qquad
 \Phi_{\rm HS}(c_b)\le\Phi_{\rm gen}(b).
\end{equation}
The inequality can be strict, even when $\eta=0$.
\end{proposition}
\begin{proof}
Fix $b>0$ and put $c:=c_b$, $p:=c^{1/2}bc^{1/2}>0$, $a:=c^{-1/2}a_0c^{-1/2}=a^*$, and $\Psi:=\mathcal C_{c^{-1/2}}\eta\mathcal C_{c^{-1/2}}$.
On the real vector space $M_m(\C)$ use the inner product $\langle x,y\rangle_{\R}:=\operatorname{Re}\Tr_m(x^*y)$.
By the proof of Lemma~\ref{lem:hs-coordinates}, $\Psi$ is completely positive, adjoint-preserving, Hilbert--Schmidt selfadjoint and satisfies $\|\Psi\|_{2\to2}<1$, so $\id+\Psi>0$.
For $w:=c^{1/2}h_bc^{1/2}=(\id+\Psi)^{-1}(a)=w^*$, we have
\begin{equation}\label{eq:hs-transformed-equations}
 (\id+\Psi)w=a,\qquad
 q_{\rm HS}(b)=\langle a,w\rangle_{\R}=\langle w,(\id+\Psi)w\rangle_{\R}\ge0.
\end{equation}
By \eqref{eq:hs-determinant-factor}, $c^{-1/2}H_bc^{-1/2}=c^{1/2}bc^{1/2}=p$ and $c^{-1/2}b^{-1}c^{-1/2}=p^{-1}$.
Under the bijection $X=c^{1/2}Yc^{1/2}$ on $M_m(\C)$, with $K(X):=pXp^{-1}$, the quadratic maximization \eqref{eq:inner-maximum} at $\varepsilon=1$ (where $\rho=\eta$) becomes
\[
 q_{\rm gen}(b)
   =\max_{X\in M_m(\C)}
    \bigl\{2\langle a,X\rangle_{\R}-\langle X,K(X)+\Psi(X^*)\rangle_{\R}\bigr\}.
\]

Choose an orthonormal basis of $\C^m$ in which $p=\operatorname{diag}(p_1,\ldots,p_m)$ with $p_1,\ldots,p_m>0$, and define a trial matrix $X\in M_m(\C)$ in this basis by
\[
 X_{jk}:=\frac{2p_k}{p_j+p_k}\,w_{jk}
 \qquad (1\le j,k\le m).
\]
Since $w=w^*$, we have $(X^*)_{jk}=\overline{X_{kj}}=\frac{2p_j}{p_j+p_k}w_{jk}$, hence $X+X^*=2w$ and $K(X)=pXp^{-1}=X^*$.
Write $X=w+iy$, where $y:=\frac{1}{2i}(X-X^*)=y^*$ has entries $y_{jk}=\frac{i(p_j-p_k)}{p_j+p_k}w_{jk}$ and $X^*=w-iy$.
Because $a,w,y,\Psi(w),\Psi(y)$ are selfadjoint, the traces $\Tr_m(ay)$, $\Tr_m(wy)$ and $\Tr_m(w\Psi(y))=\Tr_m(y\Psi(w))$ are real, so
\[
 \langle a,X\rangle_{\R}=\langle a,w\rangle_{\R},\qquad
 \langle X,K(X)\rangle_{\R}=\operatorname{Re}\Tr_m\bigl((w-iy)^2\bigr)=\Tr_m(w^2)-\Tr_m(y^2),
\]
and
\[
 \langle X,\Psi(X^*)\rangle_{\R}
   =\operatorname{Re}\Tr_m\bigl((w-iy)(\Psi(w)-i\Psi(y))\bigr)
   =\Tr_m(w\Psi(w))-\Tr_m(y\Psi(y)).
\]
Thus $\langle X,K(X)+\Psi(X^*)\rangle_{\R}=\langle w,(\id+\Psi)w\rangle_{\R}-\langle y,(\id+\Psi)y\rangle_{\R}$.
Substituting this $X$ into the maximization formula and using \eqref{eq:hs-transformed-equations} gives
\[
 q_{\rm gen}(b)
   \ge 2\langle a,w\rangle_{\R}-\langle w,(\id+\Psi)w\rangle_{\R}+\langle y,(\id+\Psi)y\rangle_{\R}
   =q_{\rm HS}(b)+\langle y,(\id+\Psi)y\rangle_{\R}
   \ge q_{\rm HS}(b)\ge0,
\]
since $\id+\Psi>0$.
In particular, since $y=0$ if and only if $[p,w]=0$ (and $w$ solves $K(w)+\Psi(w^*)=a$ when $[p,w]=0$), equality $q_{\rm gen}(b)=q_{\rm HS}(b)$ holds if and only if $[p,w]=0$.
Together with \eqref{eq:hs-determinant-factor} and the strict $\eta=0$ example in Remark~\ref{rem:hs-objectives}, this proves the claim.
\end{proof}

The remaining ingredient gives $\log\Delta(S)\le\Phi_{\rm HS}(c)$ for every $c\in\mathcal B_\eta$.
We state the estimate here; its proof in Appendix~\ref{app:comparison} uses the logarithmic primitive and Lemma~\ref{lem:imaginary-minimum}.

\begin{lemma}[Global comparison]\label{lem:hs-global}
Let $\Psi$ be completely positive and Hilbert--Schmidt selfadjoint, with $\theta:=\|\Psi\|_{2\to2}<1$, and let $T_\Psi$ be a centered selfadjoint matrix-valued semicircular element with covariance $\Psi$.
For every $a=a^*$,
\begin{equation}\label{eq:hs-global-comparison}
 \log\Delta(a+T_\Psi)
 \le-\tfrac12+\frac1{2m}\Tr_m(a(\id+\Psi)^{-1}(a)).
\end{equation}
The assertion includes determinant zero.
\end{lemma}

\begin{proof}[Proof of Proposition~\ref{prop:hs-formula}]
For each $c\in\mathcal B_\eta$, apply Lemma~\ref{lem:hs-global} to $a=c^{-1/2}a_0c^{-1/2}$ and $\Psi=\mathcal C_{c^{-1/2}}\eta\mathcal C_{c^{-1/2}}$.
Determinant multiplicativity and trace cyclicity give
\[
 \log\Delta(S)\le\Phi_{\rm HS}(c).
\]
For the converse, Lemma~\ref{lem:hs-coordinates}, Proposition~\ref{prop:hs-comparison} and Theorem~\ref{thm:main} give
\begin{equation}\label{eq:hs-infimum-chain}
 \inf_{c\in\mathcal B_\eta}\Phi_{\rm HS}(c)
 =\inf_{b>0}\Phi_{\rm HS}(c_b)
 \le\inf_{b>0}\Phi_{\rm gen}(b)=\log\Delta(S).
\end{equation}
These inequalities are valid in the extended real line.
Exponentiating proves \eqref{eq:hs-determinant}.
\end{proof}

\begin{remark}[Comparison under the change of variables]\label{rem:hs-objectives}
Lemma~\ref{lem:hs-coordinates} identifies the determinant factors under its bijection of trial domains, but the inequality between the quadratic corrections in Proposition~\ref{prop:hs-comparison} can be strict.
For example, take $\eta=0$,
\[
 a_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 b=\operatorname{diag}(1,4),\qquad
 c_b=\operatorname{diag}(1,1/2).
\]
Then $Z_b=a_0b$, $h_b=c_b^{-1}a_0c_b^{-1}$, and $q_{\rm gen}(b)=5$ whereas $q_{\rm HS}(b)=4$.
Thus $\Phi_{\rm HS}(c_b)$ and $\Phi_{\rm gen}(b)$ need not agree.
More generally, when $\eta=0$,
\[
 \begin{split}
 q_{\rm gen}(b)-q_{\rm HS}(b)
 &=\Tr_m(ba_0^2)-\Tr_m(b^{1/2}a_0b^{1/2}a_0)\\
 &=\tfrac12\|[b^{1/2},a_0]\|_{\rm HS}^2
 =\Tr_m(b)I_{\rm WY}\bigl(b/\Tr_m(b),a_0\bigr).
 \end{split}
\]
Here $I_{\rm WY}(d,a):=-\tfrac12\Tr_m([d^{1/2},a]^2)$ is the Wigner--Yanase skew information for $d\ge0$, $\Tr_m d=1$ and $a=a^*$; see \cite{Han08}.
Hence this difference vanishes exactly when $b$ and $a_0$ commute.
For every $\eta$ in the present setting, $\Phi_{\rm HS}(c_b)$ and $\Phi_{\rm gen}(b)$ coincide pointwise when $a_0=0$.
For scalar selfadjoint data $\eta(b)=\sigma b$, both $h_b$ and $Z_b$ are $a_0/(b^{-1}+2\sigma)$ and $c_b^2=\sigma+b^{-1}$, so the entire scalar formulas also coincide pointwise.

For general selfadjoint coefficient matrices, \eqref{eq:hs-infimum-chain} provides only one direction.
Lemma~\ref{lem:hs-global} supplies the other; the strict Hilbert--Schmidt formula is therefore not merely a substitution into the general formula.
\end{remark}

Finally, arbitrary complex coefficients can be treated by applying Proposition~\ref{prop:hs-formula} to the selfadjoint pencil $\mathscr H=\left(\begin{smallmatrix}0&S\\S^*&0\end{smallmatrix}\right)$.
With the normalized trace in each size, the two determinants satisfy $\Delta(\mathscr H)=\Delta(S)$.
This yields a strict-domain formula in size $2m$.
The coordinate comparison above then also uses $2m\times2m$ trial matrices, whereas Theorem~\ref{thm:main} uses $m\times m$ trial matrices.

%% file: sections/positive-pencils.tex
\section{A variational formula for strictly positive affine pencils}\label{sec:positive}

We prove Theorem~\ref{thm:positive} and relate its minimizer to the one in Theorem~\ref{thm:main}.

Throughout this section all $a_j=a_j^*$, including $a_0$, so that $S=S^*$ and $\eta(b)=\sum_j a_jba_j$.
Recall $L(b)$, $\mathcal B$ and $\mathcal B_{\rm str}$ from Definition~\ref{def:positive-feasibility}, and put
\begin{equation}\label{eq:residual}
 F(b):=a_0-b^{-1}-\eta(b),\qquad b>0.
\end{equation}
Eliminating the lower diagonal block of $L(b)$ gives $L(b)\ge0$ if and only if $F(b)\ge0$, and likewise for strict positivity.
This is the Schur complement calculation; it follows by multiplying $L(b)$ by invertible triangular block matrices to obtain $\operatorname{diag}(F(b),b)$.
In particular, the condition $L(b)\ge0$ is a linear matrix inequality: its matrix entries depend affinely on the selfadjoint variable $b$.
Both feasible sets are convex and are specified without solving a Dyson equation.

\begin{remark}[Semicircular spectral edges and semidefinite programming]
\label{rem:positive-sdp}
Kunisky's semidefinite formulation \cite[Theorem 1.9 and Section 4.1]{Kun26} of Lehner's semicircular norm formula \cite{Leh99}, applied to $-S$, gives its upper spectral edge as
\[
 \sup\spec(-S)=\inf\left\{t\in\R:
   \text{there is }b>0\text{ with }
   \begin{pmatrix}t1_m+a_0-\eta(b)&1_m\\1_m&b\end{pmatrix}\ge0
                         \right\}.
\]
The block at $t=0$ is $L(b)$.
Its Schur complement is $t1_m+F(b)$, so a negative feasible $t$ exists exactly when $F(b)>0$ for some $b>0$.
Thus the strict-positivity criterion in Theorem~\ref{thm:positive} agrees with this spectral-edge formula.
The determinant minimum and the least feasible matrix are obtained by the argument below.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:positive}]
\emph{Positivity from coefficients.}
Realize $s_1,\ldots,s_n$ on the full Fock space $\mathcal F$ via the faithful normal $*$-isomorphism $\pi$ of Section~\ref{sec:main-proof}, identifying $s_j$ with $\ell_j+\ell_j^*$.
Since the vacuum state is faithful and tracial on the generated von Neumann algebra, this realization preserves matrix spectral laws and positivity tests in $M_m(\M)$.

Given $b>0$, put $d_j:=b^{1/2}a_jb^{1/2}$ and $C:=\sum_jd_j\otimes\ell_j\in\mathcal B(\C^m\otimes\mathcal F)$.
Direct multiplication gives the square completion
\begin{equation}\label{eq:fock-square}
 b^{1/2}Sb^{1/2}=(1_m\otimes I+C)^*(1_m\otimes I+C)+b^{1/2}F(b)b^{1/2}.
\end{equation}
If $F(b)\ge\delta 1_m$ with $\delta>0$, this proves $S\ge\delta 1_m$.
Conversely, suppose $S\ge\gamma 1_m$.
For $0\le t<\gamma$ set $q(t):=E_m((S-t1_m)^{-1})>0$.
The selfadjoint Dyson equation, continued from the upper half-plane through this spectral gap, gives
\begin{equation}\label{eq:gap-dyson}
 q(t)^{-1}=a_0-t1_m-\eta(q(t)),\qquad F(q(t))=t1_m.
\end{equation}
Hence $q(t)\in\mathcal B_{\rm str}$ for $t>0$ and $q=q(0)$ belongs to $\mathcal B$.

\emph{The expectation of $S^{-1}$ is the least feasible matrix.}
Fix any $b\in\mathcal B$.
Because $F(b)\ge0$, identity \eqref{eq:fock-square} yields
\[
 (1_m\otimes I+C)^*(1_m\otimes I+C)\le b^{1/2}Sb^{1/2}.
\]
Since $C^*=\sum_j d_j\otimes\ell_j^*$ annihilates $\C^m\otimes\Omega$, every vector $w\in\C^m$ satisfies $(1_m\otimes I+C)^*(w\otimes\Omega)=w\otimes\Omega$.
Fix any $v\in\C^m$, put $w:=b^{1/2}v$, and let $\zeta:=(b^{1/2}Sb^{1/2})^{-1}(w\otimes\Omega)=b^{-1/2}S^{-1}(v\otimes\Omega)$, so that $\langle w\otimes\Omega,\zeta\rangle=\langle v\otimes\Omega,S^{-1}(v\otimes\Omega)\rangle=\langle v,qv\rangle\ge0$.
Applying the Cauchy--Schwarz inequality in $\C^m\otimes\mathcal F$ and the displayed operator bound gives
\[
 \begin{split}
 \langle v,qv\rangle^2
   &=\bigl|\langle(1_m\otimes I+C)^*(w\otimes\Omega),\zeta\rangle\bigr|^2
    =\bigl|\langle w\otimes\Omega,(1_m\otimes I+C)\zeta\rangle\bigr|^2\\
   &\le\|w\|^2\,\langle\zeta,(1_m\otimes I+C)^*(1_m\otimes I+C)\zeta\rangle\\
   &\le\|w\|^2\,\langle\zeta,b^{1/2}Sb^{1/2}\zeta\rangle
    =\langle v,bv\rangle\,\langle v,qv\rangle.
 \end{split}
\]
Since $q>0$, dividing by $\langle v,qv\rangle>0$ for every nonzero $v\in\C^m$ gives $\langle v,qv\rangle\le\langle v,bv\rangle$.
Thus
\begin{equation}\label{eq:least-feasible}
 q\le b\qquad(b\in\mathcal B).
\end{equation}

\emph{Global minimality and strictness.}
The first variation of $J$ is
\[
 dJ(b)[Y]=\Tr_m(F(b)Y),\qquad Y=Y^*.
\]
Fix any $b\in\mathcal B$ with $b\ne q$, and put $Y:=b-q$ and $b_t:=q+tY>0$ for $t\in[0,1]$.
By \eqref{eq:least-feasible}, $Y\ge0$ and $Y\ne0$.
Define $h(t):=\frac{d}{dt}J(b_t)=\Tr_m(F(b_t)Y)$.
Differentiating $F(b_t)=a_0-b_t^{-1}-\eta(b_t)$ twice in $t$ gives $\frac{d^2}{dt^2}F(b_t)=-2b_t^{-1}Yb_t^{-1}Yb_t^{-1}$, and therefore
\[
 h''(t)
   =-2\Tr_m(b_t^{-1}Yb_t^{-1}Yb_t^{-1}Y)
   =-2\Tr_m\bigl((b_t^{-1/2}Yb_t^{-1/2})^3\bigr)<0
 \qquad (t\in[0,1]),
\]
because $b_t^{-1/2}Yb_t^{-1/2}$ is positive semidefinite and nonzero.
Thus $h$ is strictly concave on $[0,1]$.
At the endpoints, $h(0)=\Tr_m(F(q)Y)=0$ by \eqref{eq:gap-dyson}, while $h(1)=\Tr_m(F(b)Y)=\Tr_m(Y^{1/2}F(b)Y^{1/2})\ge0$.
Strict concavity gives $h(t)>(1-t)h(0)+th(1)\ge0$ for all $t\in(0,1)$, so $J(b)-J(q)=\int_0^1 h(t)\dd t>0$.
This proves both global minimality and uniqueness of $q$ on $\mathcal B$.

Finally, \eqref{eq:selfadjoint-potential} at zero, where $G(0)=-q$, gives
\[
 \log\Delta(S)=\tfrac1m\left(-\log\det q
                       +\tfrac12\Tr_m(q\eta(q))\right)=J(q)/m.
\]
The last equality uses the trace of \eqref{eq:gap-dyson} at $t=0$.
Since $q(t)\rightarrow q$ and $q(t)\in\mathcal B_{\rm str}$ for $t>0$, the strict-domain infimum is the same.
It cannot be attained there because the unique minimizer on $\mathcal B$ has $F(q)=0$.
\end{proof}

The feasible set is convex.
The proof of minimality and uniqueness uses its least element and the strictly positive directional derivative of $J$ along open segments starting there; it does not require convexity of $J$.

The function $J$ in \eqref{eq:positive-objective} is the log determinant of the positive matrix
\begin{equation}\label{eq:positive-trial-matrix}
 P(b):=b^{-1/2}\exp\left(
 b^{1/2}(a_0-\tfrac12\eta(b))b^{1/2}-1_m\right)b^{-1/2}>0.
\end{equation}
Indeed, $\log\det P(b)=J(b)$, so $\Delta_m(P(b))=\exp(J(b)/m)$.

The two variational formulas minimize different functions and have different optimizers.
Under the present assumption that $S$ is strictly positive, Theorem~\ref{thm:main} gives $b_*=E_m(S^{-2})$ and $Z_{b_*}=q$, whereas Theorem~\ref{thm:positive} minimizes at $q$ itself.
The first identity of \eqref{eq:boundary-identities}, evaluated at $Z_{b_*}=q=q^*$, relates them by
\begin{equation}\label{eq:optimizer-relation}
 b_*=q^2+q\eta(b_*)q.
\end{equation}
Thus the strict-positivity formula supplies an order description of the expectation of $S^{-1}$ and a feasibility criterion in addition to the general determinant formula.

Replacing $S$ by $-S$ treats strictly negative pencils.
Nonstrict feasibility alone does not provide the positive gap used here.
For example, the scalar pencil $2+s$ has the feasible trial $b=1$, but zero belongs to its spectrum, so Theorem~\ref{thm:positive} does not apply.
The general infimum in Theorem~\ref{thm:main} continues to apply to this boundary case.

%% file: sections/ordered-minmax.tex
\section{Ordered min--max principles}\label{sec:ordered-minmax}

The preceding formulas minimize over positive definite matrices.
For certain selfadjoint pencils we can instead maximize first over a positive semidefinite matrix and then minimize over a selfadjoint matrix.
The order is essential.
We begin with scalar and isotropic covariance, where the maximum over the nonnegative variable is explicit, and then treat a different class in which the covariance is strictly positive as a Hilbert--Schmidt operator.
Throughout this section $a_j=a_j^*$ for $0\le j\le n$.

\subsection{A shifted semicircle and commuting coefficients}

For $\sigma>0$ and $a\in\R$, put
\begin{equation}\label{eq:minmax-scalar-action}
 \ell_{a,\sigma}(p,q)
 :=\frac{(a-p)^2-q^2}{2\sigma}
      +\frac12\log(p^2+q^2),
 \qquad p\in\R,\quad q\ge0,
\end{equation}
with $\log0=-\infty$.

\begin{proposition}\label{prop:minmax-scalar}
For a standard semicircular element $s$,
\begin{equation}\label{eq:minmax-scalar}
 \log\Delta(a+\sqrt\sigma\,s)
   =\min_{p\in\R}\max_{q\ge0}\ell_{a,\sigma}(p,q).
\end{equation}
For every $p$, the maximizer in $q$ is unique.
The function $p\mapsto\max_{q\ge0}\ell_{a,\sigma}(p,q)$ has a unique minimizer.
The optimizers are
\begin{equation}\label{eq:minmax-scalar-optimizer}
 p_*=
 \begin{cases}
  a/2,&|a|\le2\sqrt\sigma,\\
  \bigl(a+\operatorname{sgn}(a)\sqrt{a^2-4\sigma}\bigr)/2,
      &|a|>2\sqrt\sigma,
 \end{cases}
 \qquad q_*^2=(\sigma-p_*^2)_+.
\end{equation}
Here $r_+:=\max\{r,0\}$ for $r\in\R$.
\end{proposition}

\begin{proof}
For fixed $p$, differentiation in $r=q^2$ gives
\[
 \frac{\partial}{\partial r}
 \left(-\frac r{2\sigma}+\frac12\log(p^2+r)\right)
 =-\frac1{2\sigma}+\frac1{2(p^2+r)}.
\]
This derivative decreases strictly wherever the expression is finite.
The unique maximizing $q(p)$ therefore satisfies $q(p)^2=(\sigma-p^2)_+$, and the maximum as a function of $p$ equals
\begin{equation}\label{eq:minmax-scalar-reduced}
 f_{a,\sigma}(p):=\frac{(a-p)^2}{2\sigma}
 +\begin{cases}
    \dfrac{p^2}{2\sigma}-\dfrac12+\dfrac12\log\sigma,
          &|p|\le\sqrt\sigma,\\[3pt]
    \log|p|,&|p|\ge\sqrt\sigma.
  \end{cases}
\end{equation}
Its value and first derivative agree at both joining points.
Its second derivative is $2/\sigma$ in the inner interval and $1/\sigma-1/p^2>0$ in the two open outer intervals.
Thus it is continuously differentiable, strictly convex, and tends to $+\infty$ as $|p|\rightarrow\infty$.
Solving $f_{a,\sigma}'(p)=0$ gives \eqref{eq:minmax-scalar-optimizer}.

The scalar Dyson equation and \eqref{eq:selfadjoint-potential} give
\[
 \log\Delta(a+\sqrt\sigma\,s)
 =\begin{cases}
   \frac12\log\sigma-\frac12+\dfrac{a^2}{4\sigma},
              &|a|\le2\sqrt\sigma,\\[3pt]
   -\log|g|+\dfrac\sigma2g^2,&|a|>2\sqrt\sigma,
  \end{cases}
\]
where in the second line $g$ is the root of $\sigma g^2-ag+1=0$ with smaller absolute value.
Indeed the boundary value of the Cauchy transform in the first regime has modulus $\sigma^{-1/2}$; substitution in the same primitive gives its displayed value.
Boundary passage is justified by the semicircular spectral integral, including the endpoints.
In the second regime $g=1/p_*$ and $a-p_*=\sigma g$.
Substitution in \eqref{eq:minmax-scalar-reduced} now proves \eqref{eq:minmax-scalar} in both regimes.
\end{proof}

The pair $(p_*,q_*)$ need not be a global saddle point of $\ell_{a,\sigma}$.
If $|a|>2\sqrt\sigma$, then $q_*=0$, whereas $\ell_{a,\sigma}(p,0)\rightarrow-\infty$ as $p\rightarrow0$.
Hence $p_*$ does not minimize the slice with $q=q_*$.
The convexity used in the proof is the convexity after maximizing over $q$; it does not authorize an exchange of the two extrema.

Suppose next that all the selfadjoint coefficients of $S=a_0+\sum_{j=1}^n a_j\otimes s_j$ commute.
Simultaneous unitary diagonalization gives real entries $a_{jk}$, $1\le k\le m$.
Put $a_k:=a_{0k}$ and $\sigma_k:=\sum_{j=1}^n a_{jk}^2$.
The $k$th diagonal entry has a semicircular distribution with mean $a_k$ and variance $\sigma_k$.
Therefore, if all $\sigma_k>0$,
\begin{equation}\label{eq:minmax-commuting}
 \log\Delta(S)
 =\frac1m\min_{p\in\R^m}\max_{q\in[0,\infty)^m}
       \sum_{k=1}^m\ell_{a_k,\sigma_k}(p_k,q_k).
\end{equation}
This follows from Proposition~\ref{prop:minmax-scalar}, the block-diagonal determinant rule and separability of the successive extrema.
When $\sigma_k=0$, replace its summand by the deterministic value $\log|a_k|$ and omit its variables.
In particular a zero deterministic entry makes the logarithmic determinant $-\infty$.

\subsection{Isotropic covariance and a scalar spectral coordinate}

Assume now that
\begin{equation}\label{eq:minmax-isotropy}
 \eta(b)=\sum_{j=1}^n a_jba_j
       =\sigma\tr_m(b)1_m,\qquad \sigma>0,
\end{equation}
and let $a_0=a_0^*$ be arbitrary.
Let $\lambda_1,\ldots,\lambda_m$ be the eigenvalues of $a_0$ counted with algebraic multiplicities, write $\nu:=m^{-1}\sum_{k=1}^m\delta_{\lambda_k}$ for its eigenvalue probability measure, and define
\[
 \ell_{x,\nu,\sigma}(p,q)
 :=\frac{(x-p)^2-q^2}{2\sigma}
   +\frac12\int_\R\log\bigl((p-t)^2+q^2\bigr)\dd\nu(t).
\]
The logarithmic term is also $m^{-1}\log|\det((p+iq)1_m-a_0)|$.
For $a\in\R$ and $\nu=\delta_a$, the change of real coordinate relating this action to \eqref{eq:minmax-scalar-action} is
\[
 \ell_{x,\delta_a,\sigma}(p,q)=\ell_{a-x,\sigma}(a-p,q).
\]
The spectral coordinate and density below are the finite-atomic case of Biane's description of free convolution with a semicircular distribution \cite[Section 3, Lemma 4, Proposition 2 and Corollary 3]{Bia97}.
We give the proof in this setting together with the ordered variational expression for the logarithmic determinant.
For comparison, \cite[Theorem 1.1 and (1.6)]{BCG25} gives a branch-restricted variational formula for scalar free additive convolutions at real points below the spectrum.
That work permits more general input measures; the ordered expression below uses the finite-atomic measure $\nu$ and holds for every real $x$.

\begin{proposition}\label{prop:minmax-isotropic}
Under \eqref{eq:minmax-isotropy}, for every $x\in\R$,
\begin{equation}\label{eq:minmax-isotropic}
 \log\Delta(S-x1_m)
 =\min_{p\in\R}\max_{q\ge0}\ell_{x,\nu,\sigma}(p,q).
\end{equation}
Both successive extrema are attained, and $p\mapsto\max_{q\ge0}\ell_{x,\nu,\sigma}(p,q)$ has a unique minimizer.

More precisely, set
\[
 I(p,q):=\int_\R\frac{d\nu(t)}{(p-t)^2+q^2},
\]
interpreting a pole at $q=0$ as $+\infty$.
For fixed $p$, the maximizing $q(p)$ is zero if $I(p,0)\le1/\sigma$ and is otherwise the unique positive solution of $I(p,q)=1/\sigma$.
The function
\begin{equation}\label{eq:minmax-isotropic-coordinate}
 X(p):=p+\sigma\int_\R
          \frac{p-t}{(p-t)^2+q(p)^2}\dd\nu(t)
\end{equation}
is a strictly increasing homeomorphism of $\R$, and the minimizing $p$ is $X^{-1}(x)$.
The entire spectral measure of $S$ has the continuous density
\begin{equation}\label{eq:minmax-isotropic-density}
 \frac{d\mu_S}{dx}(x)
       =\frac{q(X^{-1}(x))}{\pi\sigma}.
\end{equation}
\end{proposition}

\begin{proof}
Differentiation in $q^2$ gives the stated maximizing condition.
The function $I(p,q)$ decreases strictly in $q>0$, so the maximizer $q(p)$ is unique and continuous: the positive branch can approach zero only at a non-pole point where $I(p,0)=1/\sigma$, while an atom of mass $w$ at $p$ forces $q(p)^2\ge\sigma w$.
The set where $q(p)>0$ is a bounded finite union of intervals.
Its endpoints solve the rational equation $I(p,0)=1/\sigma$ away from the finitely many atoms, and that equation has finitely many roots.

On an interval with $q=q(p)>0$, let
\[
 B:=\int_\R\frac{d\nu(t)}{((p-t)^2+q^2)^2},
 \qquad
 C:=\int_\R\frac{p-t}{((p-t)^2+q^2)^2}\dd\nu(t).
\]
Implicit differentiation gives $q'=-C/(qB)$ and hence
\begin{equation}\label{eq:minmax-isotropic-monotonicity}
 X'(p)=2\sigma\left(q^2B+\frac{C^2}{B}\right)>0.
\end{equation}
On an open interval where $q=0$, one has $X'(p)=1-\sigma I(p,0)>0$ except possibly at the finitely many solutions of $I(p,0)=1/\sigma$.
Continuity across the endpoints proves that $X$ is strictly increasing.
Moreover $X(p)=p+O(1/p)$ at infinity, so it maps $\R$ onto itself.

The derivative of $p\mapsto\ell_{x,\nu,\sigma}(p,q(p))$ is $(X(p)-x)/\sigma$.
This follows on each of the intervals just considered; the derivatives match at their endpoints because $q$ is continuous and no endpoint is a pole.
Consequently this function is continuously differentiable, strictly convex and coercive, with minimum at $p=X^{-1}(x)$.

It remains to identify the value.
For $z=x+i\varepsilon$, $\varepsilon>0$, the Dyson equation reduces to
\begin{equation}\label{eq:minmax-isotropic-dyson}
 G(z)=(w(z)1_m-a_0)^{-1},\qquad
 g(z):=\tr_mG(z)=\int_\R\frac{d\nu(t)}{w(z)-t},\qquad
 w(z):=z-\sigma g(z).
\end{equation}
Write $w=p+iq$, with $q>0$.
Imaginary parts give
\[
 \varepsilon=q\bigl(1-\sigma I(p,q)\bigr),
 \qquad I(p,q)<1/\sigma.
\]
Thus $|g|^2\le I(p,q)<1/\sigma$, $|w-z|\le\sqrt\sigma$, and $|w-\lambda_k|\ge\sqrt{\sigma/m}$ for every eigenvalue.
As $\varepsilon\downarrow0$, the points $w$ stay bounded and uniformly away from all poles.
Every subsequential limit satisfies the maximizing condition for $q(p)$ and the real equation $X(p)=x$.
The preceding uniqueness proves convergence to $X^{-1}(x)+i q(X^{-1}(x))$.

The primitive \eqref{eq:selfadjoint-potential} becomes
\begin{equation}\label{eq:minmax-isotropic-primitive}
 \log\Delta(S-z1_m)
 =\int_\R\log|w(z)-t|\dd\nu(t)
       +\frac\sigma2\operatorname{Re}(g(z)^2).
\end{equation}
In the boundary limit $g=(x-p-iq)/\sigma$, and the right side is exactly $\ell_{x,\nu,\sigma}(p,q)$ at $p=X^{-1}(x)$ and $q=q(p)$.
Pole separation makes the limit finite.
On the operator side, selfadjoint spectral calculus gives the same limit as the ordinary logarithmic determinant.
This proves \eqref{eq:minmax-isotropic}.

The boundary values of $g$ are continuous, and $|g(x+i\varepsilon)|\le1/\sqrt\sigma$ uniformly.
Stieltjes inversion, in the convention of \eqref{eq:stieltjes-interval}, gives \eqref{eq:minmax-isotropic-density}: dominated convergence applies on each finite interval, and \eqref{eq:stieltjes-atom} excludes atoms.
The interval formula identifies the full measure, so no singular continuous part remains.
Faithfulness identifies its support with the operator spectrum.
\end{proof}

\subsection{Strict positivity on Hilbert--Schmidt space}

Assume that the selfadjoint covariance $\eta$ is strictly positive with respect to the Hilbert--Schmidt inner product $\langle\cdot,\cdot\rangle$:
\begin{equation}\label{eq:minmax-hs-assumption}
 \Tr_m(x^*\eta(x))>0\qquad(x\ne0).
\end{equation}
Its inverse $K:=\eta^{-1}$ is a positive definite selfadjoint operator on Hilbert--Schmidt space.

\begin{remark}[Isotropic covariance and Hilbert--Schmidt positivity]\label{rem:minmax-domains}
For $m>1$, the isotropic covariance in \eqref{eq:minmax-isotropy} vanishes on every traceless matrix.
It is therefore not invertible as an operator on matrix space and does not satisfy \eqref{eq:minmax-hs-assumption}.
Thus Theorem~\ref{thm:minmax-matrix} does not include the isotropic case of Proposition~\ref{prop:minmax-isotropic} when $m>1$.
On the other hand, this isotropic map satisfies the order-flatness condition of \cite[Assumption A1]{AEK19}, since its value on $b\ge0$ is exactly $\sigma\tr_m(b)1_m$.
Order flatness therefore does not imply strict positivity on Hilbert--Schmidt space.
\end{remark}
For $u=u^*$ and $v\ge0$, define
\begin{equation}\label{eq:minmax-matrix-action}
 \mathcal H_{a_0}(u,v)
 :=\frac12\Tr_m\bigl((a_0-u)K(a_0-u)\bigr)
  -\frac12\Tr_m(vK(v))+\log|\det(u+iv)|,
\end{equation}
with value $-\infty$ when $u+iv$ is singular.
For $m=1$ and $\eta=\sigma\id$ with $\sigma>0$, this action satisfies $\mathcal H_{a_0}(u,v)=\ell_{a_0,\sigma}(u,v)$.

\begin{theorem}\label{thm:minmax-matrix}
Let $S=a_0+\sum_j a_j\otimes s_j$, with all $a_j=a_j^*$, including $a_0$, and assume \eqref{eq:minmax-hs-assumption}.
Then
\begin{equation}\label{eq:minmax-matrix}
 \log\Delta(S)
 =\frac1m\min_{u=u^*}\max_{v\ge0}\mathcal H_{a_0}(u,v).
\end{equation}
Both successive extrema are attained and the value is finite.
The function $u\mapsto\max_{v\ge0}\mathcal H_{a_0}(u,v)$ is convex and tends to $+\infty$ as $\|u\|_{\rm HS}\rightarrow\infty$.
\end{theorem}

\begin{proof}
We prove existence and uniqueness of the regularized inner maximum, then convexity after maximizing, before identifying the global ordered value and removing the regularizer.

\emph{Existence and uniqueness of the inner maximum.}
We first add a positive imaginary regularizer.
Put $D:=\eta(1_m)>0$.
Indeed a vector in the kernel of $\sum_j a_j^2$ would be killed by every $a_j$, so its rank-one projection would be in the kernel of $\eta$, contradicting \eqref{eq:minmax-hs-assumption}.
For $\varepsilon>0$, set
\begin{equation}\label{eq:minmax-matrix-regularized}
\begin{split}
 \mathcal H_{a_0,\varepsilon}(u,v)
 :={}&\frac12\Tr_m\bigl((a_0-u)K(a_0-u)\bigr)
 +\log|\det(u+iv)|\\
 &-\frac12\Tr_m\bigl((v-\varepsilon D)K(v-\varepsilon D)\bigr).
\end{split}
\end{equation}
Since $K(D)=1_m$, its difference from \eqref{eq:minmax-matrix-action} is $\varepsilon\Tr_m v-\frac12\varepsilon^2\Tr_m D$.

For fixed $u$, strict positivity of $K$ makes the negative quadratic term in $v$ dominate the logarithmic term as $\|v\|_{\rm HS}\rightarrow\infty$.
Upper semicontinuity at singular matrices, together with the finite trial $v=1_m$, gives a global maximum over $v\ge0$.
Its maximizers are uniformly bounded for $u$ in a compact set and $0\le\varepsilon\le1$.

Every maximizing $v$ is in fact positive definite if $\varepsilon>0$.
Its determinant is nonzero; write $r:=(u+iv)^{-1}=p-iq$, where $p=p^*$ and $q\ge0$.
The gradient in $v$ is $-K(v)+\varepsilon1_m+q$.
Testing positive directions and both radial directions at a maximum gives
\[
 C:=K(v)-\varepsilon1_m-q\ge0,
 \qquad \Tr_m(Cv)=0.
\]
Applying the positive map $\eta$ yields $v=\eta(q)+\varepsilon D+\eta(C)\ge\varepsilon D>0$.
The maximum is therefore interior and satisfies
\begin{equation}\label{eq:minmax-matrix-inner}
 v=\eta(q)+\varepsilon D.
\end{equation}

We prove uniqueness of the positive solution of \eqref{eq:minmax-matrix-inner} directly inside $M_m(\C)$.
Suppose $v_1,v_2>0$ both satisfy \eqref{eq:minmax-matrix-inner}, and put $r_s:=(u+iv_s)^{-1}=p_s-iq_s$ for $s=1,2$.
From $r_s^{-1}=u+iv_s$ and $(r_s^*)^{-1}=u-iv_s$, the resolvent difference identity gives $2iq_s=r_s^*-r_s=2ir_sv_sr_s^*=2ir_s^*v_sr_s$, so $q_s=r_sv_sr_s^*=r_s^*v_sr_s>0$.
Using $r_1^{-1}-r_2^{-1}=i\eta(q_1-q_2)$ and $(r_1^*)^{-1}-(r_2^*)^{-1}=-i\eta(q_1-q_2)$, we obtain
\[
 r_1-r_2=-ir_1\eta(q_1-q_2)r_2,\qquad
 r_1^*-r_2^*=ir_1^*\eta(q_1-q_2)r_2^*.
\]
Subtracting the first identity from the second and dividing by $2i$ yields
\[
 q_1-q_2=\tfrac12\bigl(r_1\eta(q_1-q_2)r_2+r_1^*\eta(q_1-q_2)r_2^*\bigr).
\]
Set $W:=q_1^{-1/2}(q_1-q_2)q_2^{-1/2}$, and for each $1\le j\le n$ define
\[
 L_j:=q_1^{-1/2}r_1a_jq_1^{1/2},\quad
 \widetilde L_j:=q_1^{-1/2}r_1^*a_jq_1^{1/2},\quad
 R_j:=q_2^{1/2}a_jr_2q_2^{-1/2},\quad
 \widetilde R_j:=q_2^{1/2}a_jr_2^*q_2^{-1/2}.
\]
Then $W=\tfrac12\sum_j L_jWR_j+\tfrac12\sum_j\widetilde L_jW\widetilde R_j$.
Because $a_j=a_j^*$, $q_s=r_s(\eta(q_s)+\varepsilon D)r_s^*=r_s^*(\eta(q_s)+\varepsilon D)r_s$, $\varepsilon D>0$ and $r_1,r_2$ are invertible, all four positive semidefinite sums $\sum_j L_jL_j^*$, $\sum_j\widetilde L_j\widetilde L_j^*$, $\sum_j R_j^*R_j$ and $\sum_j\widetilde R_j^*\widetilde R_j$ are strictly less than $1_m$.
The row and column operator norm estimate, just as in Section~\ref{sec:dyson}, therefore gives $\|W\|<\|W\|$ unless $W=0$.
Hence $W=0$, so $q_1=q_2$ and $v_1=\eta(q_1)+\varepsilon D=v_2$.
Thus the maximizing $v=v_\varepsilon(u)$ is unique.
The equation for $v_\varepsilon(u)$ is also the case of \cite[Proposition 3.1 and Remark 3.2]{Bel15} with the source variables $X=0$ and $q=\varepsilon D$.
That result describes the imaginary part of an operator-valued subordination function as a function of its real part.
Here $-\operatorname{Im}(u+iv)^{-1}=(v+uv^{-1}u)^{-1}$.

\emph{Convexity after maximizing over $v$.}
At $v=v_\varepsilon(u)$, define operators on the real Hilbert space of selfadjoint matrices by
\[
 \mathcal S_r(x):=\tfrac12(rxr^*+r^*xr),\qquad
 \mathcal A_r(x):=\operatorname{Re}(rxr),\qquad
 \mathcal C_r(x):=\operatorname{Im}(rxr).
\]
Here real and imaginary parts mean the selfadjoint parts $(X+X^*)/2$ and $(X-X^*)/(2i)$.
The map $\mathcal S_r$ is completely positive and selfadjoint for the trace pairing, and $r^*vr=rvr^*=q$.
Therefore
\[
 \eta\mathcal S_r(v)=\eta(q)=v-\varepsilon D<v.
\]
The positive-map estimate of Section~\ref{subsec:gap-tools} therefore gives $r(\eta\mathcal S_r)<1$.
The Hilbert--Schmidt selfadjoint operator $\eta^{1/2}\mathcal S_r\eta^{1/2}$ is similar to it.
Its spectrum lies in $(-1,1)$, which proves $K-\mathcal S_r>0$ as a quadratic form.
The square root $\eta^{1/2}$ here is the positive square root on Hilbert--Schmidt space; no positivity as a matrix map is used.
Since
\[
 (\mathcal S_r-\mathcal A_r)(x)=2qxq
\]
and $x\mapsto qxq$ is positive semidefinite for the trace pairing, $B:=K-\mathcal A_r$ is positive definite.
Direct differentiation of \eqref{eq:minmax-matrix-regularized} gives
\[
 \mathcal H_{uu}=B,\qquad
 \mathcal H_{vv}=-B,\qquad
 \mathcal H_{uv}=\mathcal C_r.
\]
The map $\mathcal C_r$ is selfadjoint for the real trace pairing by cyclicity.
The implicit-function theorem makes $v_\varepsilon(u)$ smooth, and the reduced Hessian is
\begin{equation}\label{eq:minmax-matrix-hessian}
 D_u^2\bigl[\max_{v\ge0}\mathcal H_{a_0,\varepsilon}(u,v)\bigr]
       =B+\mathcal C_r B^{-1}\mathcal C_r>0.
\end{equation}
This is the Schur complement obtained by eliminating the maximizing variable; compare \cite[Appendix A.5.5]{BV04}.
Thus $u\mapsto\max_{v\ge0}\mathcal H_{a_0,\varepsilon}(u,v)$ is strictly convex.
Testing $v=1_m$ also bounds it below by $\frac12\Tr_m((a_0-u)K(a_0-u))-C_0$, with $C_0$ independent of $0\le\varepsilon\le1$, because $|\det(u+i1_m)|\ge1$.
Its minimizer in $u$ exists and is unique.

\emph{Identification of the global value.}
At this minimizing $u$ and $v=v_\varepsilon(u)$, stationarity in $u$ gives $u=a_0-\eta(p)$.
Together with \eqref{eq:minmax-matrix-inner}, it gives
\[
 r^{-1}=a_0+i\varepsilon D-\eta(r),
 \qquad \operatorname{Im}r<0.
\]
The resolvent uniqueness argument identifies $r=E_m((S+i\varepsilon D)^{-1})$.
The primitive \eqref{eq:selfadjoint-potential}, after congruence by $D^{-1/2}$, gives
\begin{equation}\label{eq:minmax-matrix-value}
 m\log\Delta(S+i\varepsilon D)
 =-\log|\det r|
       +\tfrac12\operatorname{Re}\Tr_m(r\eta(r)).
\end{equation}
The right side is exactly $\mathcal H_{a_0,\varepsilon}(u,v)$ at these matrices: substitute $a_0-u=\eta(p)$ and $v-\varepsilon D=\eta(q)$.
This identifies the global ordered extremum, not merely its stationary value.

\emph{Removal of the regularizer.}
Finally, the uniform bounds on the maximizing matrices $v$ and the explicit difference $\mathcal H_{a_0,\varepsilon}-\mathcal H_{a_0}$ give local uniform convergence of $u\mapsto\max_{v\ge0}\mathcal H_{a_0,\varepsilon}(u,v)$ as $\varepsilon\downarrow0$.
The common coercive lower bound keeps the minimizing matrices $u$ in a compact set.
The minima therefore converge to a finite, attained minimum of $u\mapsto\max_{v\ge0}\mathcal H_{a_0}(u,v)$.
On the operator side set $\widetilde S:=D^{-1/2}SD^{-1/2}=\widetilde S^*$.
Then
\[
 \log\Delta(S+i\varepsilon D)
 =\frac1m\log\det D
   +\frac12\varphi_m\log(\widetilde S^2+\varepsilon^21_m)
 \rightarrow\log\Delta(S)
\]
by selfadjoint spectral calculus and determinant multiplicativity.
This proves \eqref{eq:minmax-matrix} and all its attainment claims.
\end{proof}

In the centered case $a_0=0$, the function $u\mapsto\max_{v\ge0}\mathcal H_0(u,v)$ is even, so convexity places a minimum at $u=0$.
Consequently Theorem~\ref{thm:minmax-matrix} gives
\begin{equation}\label{eq:minmax-matrix-centered}
\begin{split}
 &\max_{v>0}\left\{\log\det v-\tfrac12\Tr_m(vK(v))\right\}\\
 &\qquad=\min_{b>0}\left\{-\log\det b+\tfrac12\Tr_m(b\eta(b))\right\}-m.
\end{split}
\end{equation}
Both optimizers are unique under \eqref{eq:minmax-hs-assumption}.
Indeed the function minimized on the right is strictly convex and coercive, with stationary equation $\eta(b)=b^{-1}$.
The function maximized on the left is strictly concave and tends to $-\infty$ at its boundary and at infinity; its stationary equation is $K(v)=v^{-1}$.
The substitution $v=b^{-1}$ identifies the two optimizers and the corresponding values in \eqref{eq:minmax-matrix-centered}.
By the centered case of Theorem~\ref{thm:main}, this common value is $\frac12\log\Cap(\eta)-\frac m2$.
Here capacity is positive and the equation $\eta(b)=b^{-1}$ has a positive definite solution; the main theorem also covers covariances without these properties.

\subsection{Why the covariance hypothesis matters}

Complete positivity alone does not suffice for the formula involving $\eta^{-1}$ in \eqref{eq:minmax-matrix}.
Let
\[
 Z:=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 X:=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \eta(b)=ZbZ,\qquad a_0=tX,\quad t>0.
\]
This covariance is completely positive, invertible and Hilbert--Schmidt selfadjoint, but $K=\eta$ satisfies $K(X)=-X$.
At $u=0$, the function $v\mapsto\mathcal H_{a_0}(0,v)$ is
\[
 -t^2+\log\det v-\tfrac12\Tr_2(vZvZ).
\]
For $v>0$ with diagonal entries $\alpha,\delta$, $\Tr_2(vZvZ)=(\alpha-\delta)^2+2\det v$.
The inequality $\log r-r\le-1$ for $r>0$ shows that the maximum over $v\ge0$ is $-t^2-1$, achieved at $v=1_2$.
Singular $v$ gives value $-\infty$.
The right-hand side of \eqref{eq:minmax-matrix} is therefore at most $-(1+t^2)/2$.
In contrast, the actual pencil $S=tX+Z\otimes s$ satisfies
\[
 S^2=(t^2+s^2)1_2,\qquad
 \log\Delta(S)=\tfrac12\tau\log(t^2+s^2)>-\tfrac12.
\]
The final inequality follows by comparison with $\tau\log(s^2)=-1$.
Thus deleting \eqref{eq:minmax-hs-assumption} changes the variational value, not just the proof of convexity.
Like the scalar formula, the matrix identity maximizes in $v$ first and then minimizes in $u$; it does not assert a global saddle point or an interchange of extrema.

\begin{remark}[An ordered form without inverting $\eta$]\label{rem:minmax-square-completion}
There is also an ordered form of the strict Hilbert--Schmidt formula which does not require an inverse covariance.
For $b>0$, let $c_b$ be the positive definite matrix defined in \eqref{eq:hs-balanced-scale}.
Since $\mathcal C_{c_b}+\eta$ is positive definite on selfadjoint matrices, quadratic conjugacy, as in \cite[Example 3.22]{BV04}, gives
\begin{align*}
 \frac12\Tr_m\bigl(a_0(\mathcal C_{c_b}+\eta)^{-1}(a_0)\bigr)
 =\max_{h=h^*}\bigl\{\Tr_m(a_0h)
       -\tfrac12\Tr_m(hc_bhc_b+h\eta(h))\bigr\}.
\end{align*}
The unique maximizer is $h=(\mathcal C_{c_b}+\eta)^{-1}(a_0)$.
Inserting this identity in Proposition~\ref{prop:hs-formula} and using \eqref{eq:hs-determinant-factor} yields
\begin{equation}\label{eq:minmax-hs-square-completion}
\begin{split}
 \log\Delta(S)=-\frac12+\inf_{b>0}\max_{h=h^*}
 \biggl\{&\frac1{2m}\log\frac{\det(1_m+\eta(b))}{\det b}
       +\tr_m(a_0h)\\
       &-\frac12\tr_m(hc_bhc_b+h\eta(h))\biggr\}.
\end{split}
\end{equation}
This identity holds for all selfadjoint coefficients and does not use $\eta^{-1}$.
Unlike \eqref{eq:minmax-matrix}, it does not assert attainment of the infimum over $b$.
\end{remark}

%% file: sections/spectral.tex
\section{Spectral applications}\label{sec:spectral}

Throughout this section let
\[
 T=a_0+\sum_{j=1}^n a_j\otimes s_j\in M_m(\M),\qquad
 S_z:=T-z1_m,\qquad a_z:=a_0-z1_m,
\]
with arbitrary complex coefficient matrices.
We keep the maps $\eta$ and $\rho$ from \eqref{eq:coefficient-maps}.
Applying Theorem~\ref{thm:main} to $S_z$ gives the logarithmic potential of $\mu_T$ and characterizes $\spec(T)$.

\subsection{Shifted potentials and spectral interpretation}
For $b>0$, write $Z_b(z):=\mathcal T_b^{-1}(a_z)$ and
\[
 \mathcal V_z(b):=\log\det H_b-\log\det b-m
                   +\operatorname{Re}\Tr_m(a_z^*Z_b(z)),
 \qquad H_b=1_m+\eta(b).
\]
Theorem~\ref{thm:main} gives
\begin{equation}\label{eq:shifted-potential}
 u(z):=\log\Delta(S_z)=\frac1{2m}\inf_{b>0}\mathcal V_z(b),
\end{equation}
with the value $-\infty$ permitted.
It also gives
\begin{equation}\label{eq:full-spectrum}
 z\notin\spec(T)
 \quad\Longleftrightarrow\quad
 \mathcal V_z\text{ has a critical point}
 \quad\Longleftrightarrow\quad
 \inf_{b>0}\mathcal V_z(b)\text{ is attained}.
\end{equation}
At a point of the resolvent set, the unique minimizer is $b_z=E_m((S_z^*S_z)^{-1})$.
The criterion concerns bounded invertibility; finiteness of $u(z)$ alone does not imply it.

We use the Wirtinger derivatives $\partial_z:=(\partial_x-i\partial_y)/2$ and $\partial_{\bar z}:=(\partial_x+i\partial_y)/2$, where $z=x+iy$.
\begin{definition}\label{def:brown}
The Brown measure of $T$ with respect to $\varphi_m$ is the probability measure
\begin{equation}\label{eq:brown-definition}
 \mu_T:=\frac1{2\pi}\nabla_z^2u,\qquad
 \nabla_z^2:=4\partial_{\bar z}\partial_z,
\end{equation}
where the Laplacian is taken in the sense of distributions.
\end{definition}
Here $u$ is subharmonic and locally integrable, and $\supp\mu_T\subseteq\spec(T)$.
With the normalization at infinity fixed by the determinant, it is exactly the logarithmic potential
\begin{equation}\label{eq:brown-logarithmic-potential}
 u(z)=\int_{\C}\log|z-w|\dd\mu_T(w).
\end{equation}
These properties of the Brown measure are recalled in \cite[Chapter 11, Theorem 5, Definition 6 and (11.6)--(11.8)]{MS17}.
We use them to interpret the variational formula without assuming $\supp\mu_T=\spec(T)$.
For scalar noncommutative polynomials $P$ in free semicircular variables, this equality is proved in \cite[Theorem 1.3]{CKMYZ26}, whereas its general validity for arbitrary matrix-coefficient pencils is not used here.

For $\varepsilon>0$, set
\begin{equation}\label{eq:spectral-potential}
 u_\varepsilon(z):=\tfrac12\varphi_m
                   \log(S_z^*S_z+\varepsilon^21_m).
\end{equation}
The rescaled minimum \eqref{eq:scaled-minimum} reads
\begin{equation}\label{eq:brown-regularized-minimum}
 u_\varepsilon(z)=\frac1{2m}\min_{b>0}F_\varepsilon(z,b),
 \qquad F_\varepsilon(z,b):=\mathcal V_z(b)+\varepsilon^2\Tr_m b.
\end{equation}
Its unique minimizer $b_\varepsilon(z)$ and the matrix $Z_\varepsilon(z)=\mathcal T_{b_\varepsilon(z)}^{-1}(a_z)$ are
\begin{equation}\label{eq:brown-regularized-optimizer}
 \begin{split}
 b_\varepsilon(z)&=E_m((S_z^*S_z+\varepsilon^21_m)^{-1}),\\
 Z_\varepsilon(z)&=Z_{b_\varepsilon(z)}(z)
     =E_m((S_zS_z^*+\varepsilon^21_m)^{-1}S_z).
 \end{split}
\end{equation}
We will use these matrices both to recover radial masses and to compute a regularized density.
The regularized Cauchy transform and its relation to hermitization are developed in \cite[arXiv version, Sections~2.1.6 and~2.2]{BSS18}.
Here \eqref{eq:brown-regularized-minimum} expresses the same regularized potential through a positive-matrix minimum.

\subsection{Determinant lower bounds and atoms of the Brown measure}
\label{subsec:brown-atoms}
We first prove Corollary~\ref{cor:brown-capacity}, then locate the possible atoms without assuming positive capacity.
For $a\in M_m(\C)$ and $b>0$, put $q_a(b):=\operatorname{Re}\Tr_m(a^*\mathcal T_b^{-1}(a))$.

\begin{proof}[Proof of Corollary~\ref{cor:brown-capacity}]
Use the real inner product $\langle X,Y\rangle_{\R}:=\operatorname{Re}\Tr_m(X^*Y)$.
The positivity established in \eqref{eq:quadratic-lower-bound}, at $\varepsilon=1$, implies
\[
 q_a(b)=\langle a,\mathcal T_b^{-1}(a)\rangle_{\R}\ge0.
\]
Put $T_0:=\sum_j a_j\otimes s_j$.
Taking infima in Theorem~\ref{thm:main} gives, for every $a\in M_m(\C)$,
\begin{equation}\label{eq:brown-capacity-lower-bound}
 \Delta(a+T_0)\ge\Delta(T_0)
               =e^{-1/2}\Cap(\eta)^{1/(2m)}.
\end{equation}
Taking $a=a_0-z1_m$ proves \eqref{eq:intro-uniform-bound}.
At positive capacity, this gives the uniform bound
\[
 u(z)\ge -\frac12+\frac1{2m}\log\Cap(\eta)>-\infty.
\]
An atom at $z$ would make \eqref{eq:brown-logarithmic-potential} equal $-\infty$ there, since its positive part is bounded on the compact support.
This proves the assertion about atoms.
\end{proof}

\begin{proposition}[Possible atom locations]\label{prop:brown-atoms}
For every $z\in\C$,
\begin{equation}\label{eq:brown-atom-locations}
 \det(a_0-z1_m)\ne0\ \Longrightarrow\ \Delta(T-z1_m)>0.
\end{equation}
In particular every atom of $\mu_T$ belongs to $\spec(a_0)$.
\end{proposition}
\begin{proof}
Put $T_0:=\sum_j a_j\otimes s_j$, and let $u_0$ be the logarithmic potential of $\mu_{T_0}$.
Applying Theorem~\ref{thm:main} to $T_0-re^{i\theta}1_m$ and using the real-linearity of $\mathcal T_b^{-1}$, we obtain
\begin{equation}\label{eq:brown-ray-monotonicity}
 u_0(re^{i\theta})=\frac1{2m}\inf_{b>0}
 \{A(b)+r^2q_{-e^{i\theta}1_m}(b)\},\qquad
 A(b):=\log\det H_b-\log\det b-m.
\end{equation}
Since $q_{-e^{i\theta}1_m}(b)\ge0$ by \eqref{eq:quadratic-lower-bound}, the potential is nondecreasing in $r\ge0$ for each fixed $\theta$.
It cannot take the value $-\infty$ at a positive radius.
Indeed, for any bounded real interval $I$ and any $w\in\C$,
\[
 \int_I\log^-|re^{i\theta}-w|\dd r
 \le\int_{-1}^1-\log|t|\dd t=2,
 \qquad \log^-t:=\max\{-\log t,0\}.
\]
The inequality follows from $|re^{i\theta}-w|\ge|r-\operatorname{Re}(e^{-i\theta}w)|$.
The positive logarithmic part is uniformly bounded when $w$ ranges over a compact set.
Fubini's theorem therefore shows that a compactly supported logarithmic potential is integrable on every finite line segment.
If $u_0(r_0e^{i\theta})=-\infty$ for $r_0>0$, monotonicity would make it $-\infty$ on $[r_0/2,r_0]e^{i\theta}$, a contradiction.
Hence $\Delta(T_0-z1_m)>0$ for $z\ne0$.

Now suppose $A:=a_0-z1_m$ is invertible and write
\[
 T-z1_m=A(1_m+C),\qquad
 C:=\sum_j A^{-1}a_j\otimes s_j.
\]
The centered conclusion applied to $C$ at the shift $-1$ gives $\Delta(1_m+C)>0$.
By determinant multiplicativity,
\[
 \Delta(T-z1_m)=\Delta_m(A)\,\Delta(1_m+C)>0.
\]
This proves \eqref{eq:brown-atom-locations} and the last assertion.
\end{proof}

The atom locations in Proposition~\ref{prop:brown-atoms} need not all carry positive mass.
Nor does atomlessness imply absolute continuity with respect to planar area.
For example, if $T=s$ is a standard selfadjoint semicircular element, then $\eta=\id$ and $\Cap(\eta)=1$, while $\mu_T$ is supported on $\R$.

A second distinction concerns regularization at a fixed point.
Spectral calculus gives
\begin{equation}\label{eq:brown-kernel-limit}
 \lim_{\varepsilon\downarrow0}\varepsilon^2
               \tr_m b_\varepsilon(z)
   =\varphi_m(\mathbf{1}_{\{0\}}(S_z^*S_z)).
\end{equation}
This is the trace of the kernel projection of $S_z$, which need not equal $\mu_T(\{z\})$.
More generally, the former is at most the latter; see \cite[Section~2.1, p.~12]{ACSY24} for this distinction between point-spectrum weights and atoms of the Brown measure.
For the deterministic matrix $T=\left(\begin{smallmatrix}0&1\\0&0\end{smallmatrix}\right)$, the right side at zero is $1/2$, whereas $\mu_T=\delta_0$: indeed $\log\Delta(T-z1_2)=\log|z|$.
Thus divergence of $b_\varepsilon(z)$ alone does not determine $\mu_T(\{z\})$.

\subsection{Centered pencils with vanishing \texorpdfstring{$\rho$}{rho}}
\label{subsec:brown-radial}
Assume in this subsection that $a_0=0$ and $\rho=0$ as a map on $M_m(\C)$.

\begin{example}[Matrix coefficients and free circular elements]
\label{ex:brown-circular-coefficients}
Let $s_1,\ldots,s_{2r}$ be free standard semicircular elements and set
\[
 c_k:=\frac{s_{2k-1}+is_{2k}}{\sqrt2},\qquad 1\le k\le r.
\]
Then $c_1,\ldots,c_r$ are free standard circular elements.
For matrices $d_1,\ldots,d_r\in M_m(\C)$, the operator
\[
 T:=\sum_{k=1}^r d_k\otimes c_k
\]
is a centered semicircular pencil with coefficients
\[
 a_{2k-1}=\frac{d_k}{\sqrt2},\qquad
 a_{2k}=\frac{id_k}{\sqrt2}.
\]
For every $x\in M_m(\C)$, these pairs give
\[
 \rho(x)=\frac12\sum_{k=1}^r
           \bigl(d_kxd_k+(id_k)x(id_k)\bigr)=0,
 \qquad
 \eta(x)=\sum_{k=1}^r d_kxd_k^*.
\]
Thus Proposition~\ref{prop:brown-radial} applies to $T$ with this map $\eta$.
\end{example}

For a centered semicircular pencil, all $M_m(\C)$-valued cumulants of $(T,T^*)$ except those of order two vanish.
The condition $\rho=0$ also gives $E_m(TxT)=E_m(T^*xT^*)=0$.
Its only possibly nonzero cumulants are therefore
\[
 E_m(TxT^*)=\eta(x),\qquad E_m(T^*xT)=\eta^*(x),
 \qquad x\in M_m(\C).
\]
By \cite[Theorem 2.9(b)]{DG24}, $T$ is $M_m(\C)$-valued $R$-diagonal.
Since all cumulants of order greater than two vanish, \cite[Definition 2.10]{DG24} identifies $T$ as an $M_m(\C)$-valued circular element.
These cumulants are unchanged when $T$ is replaced by $e^{i\theta}T$, so its $M_m(\C)$-valued $*$-distribution is rotation invariant.
We now apply Theorem~\ref{thm:main} to $T-z1_m$ to prove Proposition~\ref{prop:brown-radial} and the following formulas for the logarithmic potential and density of $\mu_T$.

\begin{proposition}[Radial density and minimizers]\label{prop:brown-radial-details}
The function $f$ in Proposition~\ref{prop:brown-radial} is given by
\begin{equation}\label{eq:brown-radial-envelope}
 f(s)=\frac1{2m}\inf_{b>0}
 \left\{\log\det H_b-\log\det b-m
                       +s\Tr_m(H_b^{-1}b)\right\}.
\end{equation}
The radial distribution $F$ in \eqref{eq:brown-radial-cdf} is locally Lipschitz on $(0,\infty)$, and
\begin{equation}\label{eq:brown-radial-density}
 \mu_T=\alpha\delta_0+\beta(z)\dd^2z,\qquad
 \beta(z)=\frac1\pi F'(|z|^2),\qquad
 0\le\beta(z)\le\frac{F(|z|^2)}{\pi|z|^2}
              \le\frac1{\pi|z|^2}\quad\text{a.e. }z\ne0,
\end{equation}
where $\alpha:=\lim_{s\downarrow0}F(s)$.
For every $s>0$,
\begin{equation}\label{eq:brown-radial-optimizer}
 F(s)=\frac{s}{m}\lim_{\varepsilon\downarrow0}
 \Tr_m\bigl((1_m+\eta(b_\varepsilon(s)))^{-1}b_\varepsilon(s)\bigr),
\end{equation}
where the minimizer in \eqref{eq:brown-regularized-optimizer} depends only on $s=|z|^2$.
\end{proposition}
\begin{proof}[Proof of Propositions~\ref{prop:brown-radial} and
\ref{prop:brown-radial-details}]
Since $\rho=0$, the solution of $\mathcal T_b(Z_b(z))=-z1_m$ is $Z_b(z)=-zH_b^{-1}b$.
Substitution in \eqref{eq:shifted-potential} proves \eqref{eq:brown-radial-envelope}.
Its slope at each fixed trial is positive, so $f$ is nondecreasing and concave.
Radiality of the potential gives rotation invariance of its distributional Laplacian.
Let $\nu$ be the image of $\mu_T$ under $z\mapsto|z|^2$.
Averaging the logarithmic kernel over angles yields
\begin{equation}\label{eq:brown-radial-log-kernel}
 f(s)=\frac12\int_{[0,\infty)}\log\max\{s,t\}\dd\nu(t),
 \qquad s>0.
\end{equation}
The scalar identity used here is $(2\pi)^{-1}\int_0^{2\pi}\log|r-te^{i\theta}|\dd\theta =\log\max\{r,t\}$; it follows by expanding the logarithm after factoring out the larger radius, and by an integrable limit when the radii agree.
Compact support bounds the positive part, while the identity bounds the integrated negative part.
Thus the interchange of integrals is valid and the result is finite.

The left and right derivatives of \eqref{eq:brown-radial-log-kernel} are
\[
 f'_-(s)=\frac{\nu([0,s))}{2s},\qquad
 f'_+(s)=\frac{\nu([0,s])}{2s}.
\]
The measure inequality gives $f'_-(s)\le f'_+(s)$, while concavity gives the opposite inequality.
Hence $\nu(\{s\})=0$ for every $s>0$, $f\in C^1((0,\infty))$, and \eqref{eq:brown-radial-cdf} follows.
Also $F(s)/s=2f'(s)$ is nonincreasing.
For $0<s_1<s_2$ this implies
\[
 0\le F(s_2)-F(s_1)
 \le (s_2-s_1)\frac{F(s_1)}{s_1}
 \le\frac{s_2-s_1}{s_1}.
\]
Thus $F$ is locally Lipschitz, with $0\le F'(s)\le F(s)/s$ almost everywhere.
Polar coordinates, $\dd^2z=\tfrac12\dd s\dd\theta$, now give \eqref{eq:brown-radial-density}.
Every possible singular part is concentrated at zero.

The function $F_\varepsilon(z,b)$ in \eqref{eq:brown-regularized-minimum} depends on $z$ only through $s=|z|^2$.
Write $u_\varepsilon(z)=f_\varepsilon(s)$.
Uniqueness of the minimizer makes $b_\varepsilon$ independent of the argument of $z$.
This minimizer is smooth for $s>0$, either from its resolvent expression along $z=\sqrt{s}$ or by differentiation of the stationary equation.
Differentiating the minimum value therefore gives
\[
 f_\varepsilon'(s)=\frac1{2m}
          \Tr_m(H_{b_\varepsilon(s)}^{-1}b_\varepsilon(s)).
\]
The functions $f_\varepsilon$ are concave and decrease to $f$.
For a fixed positive $s$, bound their derivatives between their left and right secant slopes.
First send $\varepsilon$ to zero, then send the secant increment to zero.
Since $f$ is differentiable, $f_\varepsilon'(s)\rightarrow f'(s)$, proving \eqref{eq:brown-radial-optimizer}.

For the spectrum, Corollary~\ref{cor:brown-contour-mass} below (whose proof uses only Theorem~\ref{thm:main} and is independent of this subsection) gives \eqref{eq:brown-affine-circular-spectrum} for arbitrary $a_0$ when $\rho=0$.
Specializing \eqref{eq:brown-affine-circular-spectrum} to $a_0=0$, where $\spec(a_0)=\{0\}$ and $a_z^{-1}\eta(x)a_z^{-*}=|z|^{-2}\eta(x)$ for $z\ne0$, immediately yields \eqref{eq:brown-spectral-disk}.
Finally Corollary~\ref{cor:brown-capacity} removes the origin atom when capacity is positive.
\end{proof}

The spectral disk in \eqref{eq:brown-spectral-disk} is the full operator spectrum.
The argument above does not show that $\supp\mu_T$ fills that disk.
The estimate on $F(s)/s$ concerns the average mass per unit squared radius; it does not assert that the pointwise density is nonincreasing.
At zero the density need not have a finite bound.

Under the stronger two-sided flatness assumption $c\tr_m(x)1_m\le\eta(x)\le C\tr_m(x)1_m$ for all $x\ge0$, with $C>c>0$, Alt and Kr\"uger prove analyticity and positive upper and lower bounds for the density inside the disk \cite[Proposition~2.9 and Theorem~2.5]{AK20}.
The argument above allows degenerate maps and yields the weaker regularity stated in Propositions~\ref{prop:brown-radial} and~\ref{prop:brown-radial-details}.

\begin{remark}[Comparison with scalar $R$-diagonal elements]
\label{rem:brown-scalar-r-diagonal}
For a scalar $R$-diagonal element, represented in $*$-distribution as $uh$ with $u$ Haar unitary, $h\ge0$ nonconstant and $u,h$ free, Haagerup and Larsen describe the radial distribution through the $S$-transform of the law of $h^2$ \cite[author preprint, Theorem~4.4]{HL00}.
The formula above instead uses the matrix covariance map and its variational minimizers.
The condition $\rho=0$ gives circularity over $M_m(\C)$ in Example~\ref{ex:brown-circular-coefficients}; it does not by itself give scalar $R$-diagonality with respect to $\varphi_m$.
Thus the scalar $S$-transform formula requires an additional hypothesis in the matrix-coefficient setting.
\end{remark}

\subsection{An invertibility criterion and enclosed mass}
The attainment criterion can be expressed using an invertible matrix and a spectral-radius bound.
For $g\in M_m(\C)$ invertible, put
\[
 \Psi_g(x):=g\eta(x)g^*.
\]
\begin{proposition}\label{prop:brown-stable-resolvent}
A point $z$ lies outside $\spec(T)$ if and only if there is an invertible $g\in M_m(\C)$ such that
\begin{equation}\label{eq:brown-stable-resolvent}
 a_z=g^{-1}+\rho(g),\qquad r(\Psi_g)<1.
\end{equation}
This matrix is unique and equals $g_z=E_m(S_z^{-1})$.
The unique minimizer is
\begin{equation}\label{eq:brown-stable-minimizer}
 b_z=(\id-\Psi_{g_z})^{-1}(g_zg_z^*)
     =\sum_{k\ge0}\Psi_{g_z}^k(g_zg_z^*)>0.
\end{equation}
The strict spectral-radius condition is equivalent to the existence of a positive matrix $b$ with $b-\Psi_g(b)>0$.
\end{proposition}
\begin{proof}
If $z\notin\spec(T)$, Theorem~\ref{thm:main} gives an attained minimum.
The identities \eqref{eq:boundary-identities} then give \eqref{eq:brown-stable-resolvent} with $g=Y^*$ and $b-g\eta(b)g^*=gg^*>0$.
The positive-map estimate of Section~\ref{subsec:gap-tools} therefore gives $r(\Psi_g)<1$.

Conversely, suppose \eqref{eq:brown-stable-resolvent} holds and define $b$ by the positive series in \eqref{eq:brown-stable-minimizer}.
Then $b=gH_bg^*$.
Put $Y:=g^*$.
We have
\[
 H_bYb^{-1}=g^{-1},\qquad
 H_bYb^{-1}+\rho(Y^*)=a_z,
\]
so $Y=\mathcal T_b^{-1}(a_z)$.
Also $H_b^{-1}-Yb^{-1}Y^*=0$ and $Y^*H_bY=b$.
These two identities give \eqref{eq:unregularized-critical}.
Theorem~\ref{thm:main} therefore gives $z\notin\spec(T)$, $g=E_m(S_z^{-1})$ and $b=b_z$.
It also proves uniqueness.

The implication from $b-\Psi_g(b)>0$ to $r(\Psi_g)<1$ has already been proved.
For the reverse implication, $r(\Psi_g)<1$ makes $b:=\sum_{k\ge0}\Psi_g^k(1_m)>0$ a solution of $b-\Psi_g(b)=1_m$.
\end{proof}

The equation $a_z=g^{-1}+\rho(g)$ alone need not determine $E_m(S_z^{-1})$.
The additional condition $r(\Psi_g)<1$ selects that matrix; equivalently, one can find $b>0$ with $b-\Psi_g(b)>0$.

\begin{corollary}\label{cor:brown-contour-mass}
Let $\Gamma$ be a positively oriented piecewise smooth simple closed curve in the resolvent set of $T$, and let $\Omega$ be its bounded interior.
Then
\begin{equation}\label{eq:brown-contour-mass}
 \mu_T(\Omega)=-\frac1{2\pi i}\int_\Gamma\tr_m(g_z)\dd z.
\end{equation}
If $\rho=0$, the full spectrum and the exterior potential are
\begin{align}
 \spec(T)&=\spec(a_0)\cup
 \{z\notin\spec(a_0):r(x\mapsto a_z^{-1}\eta(x)a_z^{-*})\ge1\},
                                  \label{eq:brown-affine-circular-spectrum}\\
 u(z)&=\log\Delta_m(a_z)
       =\frac1m\log|\det a_z|,
 \qquad z\notin\spec(T).          \label{eq:brown-exterior-potential}
\end{align}
In this case
\begin{equation}\label{eq:brown-eigenvalue-mass}
 \mu_T(\Omega)=\frac1m
   \#\{\text{eigenvalues of }a_0\text{ in }\Omega,
                        \text{ counted algebraically}\}.
\end{equation}
\end{corollary}
\begin{proof}
By Proposition~\ref{prop:brown-stable-resolvent}, $g_z=E_m(S_z^{-1})$ off the spectrum.
Differentiation of the trace logarithm gives
\[
 2\partial_z u(z)=-\varphi_m(S_z^{-1})=-\tr_m(g_z).
\]
Differentiating \eqref{eq:brown-logarithmic-potential} there instead gives $2\partial_z u(z)=\int(z-w)^{-1}\dd\mu_T(w)$.
The curve has positive distance from $\supp\mu_T$, so integration and the scalar Cauchy formula prove \eqref{eq:brown-contour-mass}.

If $\rho=0$, \eqref{eq:brown-stable-resolvent} forces $g_z=a_z^{-1}$.
The equation has no solution when $a_z$ is singular.
When $a_z$ is invertible, $r(\Psi_{g_z})<1$ holds exactly under the strict inequality complementary to \eqref{eq:brown-affine-circular-spectrum}.
At a resolvent point, $b_z=a_z^{-1}H_{b_z}a_z^{-*}$ and $Z_{b_z}(z)=a_z^{-*}$.
Thus $\det H_{b_z}/\det b_z=|\det a_z|^2$, while the quadratic correction equals $\operatorname{Re}\Tr_m(a_z^*a_z^{-*})=m$.
Substitution proves \eqref{eq:brown-exterior-potential} in every resolvent component.
Finally $-g_z=(z1_m-a_0)^{-1}$ in \eqref{eq:brown-contour-mass}, and the finite-dimensional argument principle proves \eqref{eq:brown-eigenvalue-mass}.
\end{proof}

In particular, the mass of any region separated by such a contour is a multiple of $1/m$ when $\rho=0$.
The contour hypothesis is part of this statement; it does not give an unconditional formula for the mass of each atom of $\mu_T$.

\begin{remark}[Diagonal variance profiles]
\label{rem:brown-variance-profile}
Assume $\rho=0$, $a_0=\operatorname{diag}(\alpha_1,\ldots,\alpha_m)$ and $\eta(x)=\operatorname{diag}(\sum_j s_{ij}x_{jj})$, with $s_{ij}\ge0$.
Put $\mathsf S=(s_{ij})$ and $D_z:=\operatorname{diag}(|\alpha_i-z|^{-2})$ for $z\notin\spec(a_0)$.
The map $x\mapsto a_z^{-1}\eta(x)a_z^{-*}$ vanishes on matrices with zero diagonal and restricts to $D_z\mathsf S$ on diagonal matrices.
Hence its spectral radius equals $r(D_z\mathsf S)$.
In this case \eqref{eq:brown-affine-circular-spectrum} reduces to the variance-profile test for a deformed circular element over a commutative base.
Alt and Kr\"uger use the same threshold $r(\mathsf S D_z)=1$ in \cite[arXiv version, Proposition~5.16]{AK26}; the two products are similar.
Under their block-primitivity assumption A1 and data regularity assumption A2, they also identify the support of the Brown measure and prove boundedness and interior analyticity of the density \cite[arXiv version, Theorem~2.2]{AK26}.
Assumption A2 is automatic for a finite base, whereas A1 remains an additional condition.
The elementary reduction above requires neither condition and concerns the operator spectrum.
\end{remark}

\begin{remark}[Spectral subspaces]
\label{rem:brown-spectral-subspaces}
When the ambient algebra is a $\mathrm{II}_1$-factor, Haagerup and Schultz associate to every Borel set $B$ an invariant spectral subspace whose projection has trace $\mu_T(B)$ \cite[Theorem~1.1]{HS09}.
For a region separated by a resolvent contour, the subspace is the range of the Riesz idempotent $e_\Omega:=(2\pi i)^{-1}\int_\Gamma(z1_m-T)^{-1}\dd z$; compare \cite[Introduction, (1.3)]{HS09}.
Thus \eqref{eq:brown-contour-mass} computes the mass of this spectral block.
Under $\rho=0$, the further eigenvalue-count identity follows from the finite-dimensional argument principle.
\end{remark}

\subsection{Density from the variational optimizer}
\label{subsec:brown-density}
We first compute the density of the regularized Brown measure for $\varepsilon>0$; the passage to $\mu_T$ below is weak convergence.
To differentiate the minimum value, we prove that the Hessian at the minimizer is positive definite, using a positive matrix regularizer.
A full matrix regularizer $D>0$ allows perturbations $D+tk$ for every selfadjoint $k$ and sufficiently small real $t$, providing all directions needed to identify the inverse Hessian by differentiating stationarity.
All gradients and Hessians with respect to $b$ are taken on the real Hilbert space of selfadjoint matrices with the Hilbert--Schmidt pairing $\langle k,l\rangle=\Tr_m(kl)$.

\begin{lemma}\label{lem:brown-matrix-regularizer}
Fix an affine pencil $S$ as in Definition~\ref{def:affine-pencil}, and let $\mathcal V$ be the function in \eqref{eq:main-action}.
For every $D\in M_m(\C)$ with $D>0$,
\begin{equation}\label{eq:brown-matrix-regularizer}
 \tfrac12\varphi_m\log(S^*S+D)
 =\frac1{2m}\min_{b>0}\{\mathcal V(b)+\Tr_m(Db)\}.
\end{equation}
Its unique minimizer is $b_D=E_m((S^*S+D)^{-1})$.
The real Hessian $\mathfrak H_D:=D_b^2\mathcal V(b_D)$ is positive definite.
Its inverse on selfadjoint matrices extends complex-linearly to a completely positive map on $M_m(\C)$ given by
\begin{equation}\label{eq:brown-inverse-hessian}
 \mathfrak H_D^{-1}(k)
 =E_m((S^*S+D)^{-1}k(S^*S+D)^{-1}).
\end{equation}
\end{lemma}
\begin{proof}
Apply \eqref{eq:scaled-minimum}, at $\varepsilon=1$, to $SD^{-1/2}$.
Its coefficient maps are
\[
 \eta_D(x):=\eta(D^{-1/2}xD^{-1/2}),\qquad
 \rho_D(x):=\sum_j a_jD^{-1/2}xa_jD^{-1/2}.
\]
Use the trial bijection $b':=D^{1/2}bD^{1/2}$.
If $Z=\mathcal T_b^{-1}(a_0)$, the corresponding solution for $SD^{-1/2}$ is $Z'=ZD^{1/2}$: its equation is the old equation multiplied on the right by $D^{-1/2}$.
The quadratic correction $\operatorname{Re}\Tr_m(a_0^*Z)$ is unchanged, the logarithm of the determinant ratio decreases by $\log\det D$, and the linear term is $\Tr_m(Db)$.
The same determinant term appears on the operator side: setting $Q:=S^*S+D>0$, determinant multiplicativity applied to $(SD^{-1/2})^*(SD^{-1/2})+1_m=D^{-1/2}QD^{-1/2}=(Q^{1/2}D^{-1/2})^*(Q^{1/2}D^{-1/2})$ gives
\begin{align*}
 \tfrac12\varphi_m\log(D^{-1/2}QD^{-1/2})
   &=\log\Delta(Q^{1/2}D^{-1/2})
    =\log\Delta(Q^{1/2})+\log\Delta_m(D^{-1/2})\\
   &=\tfrac12\varphi_m\log Q-\frac1{2m}\log\det D.
\end{align*}
This proves \eqref{eq:brown-matrix-regularizer}.
Transforming the known unique minimizer gives $b_D$ as stated.

Put $Q_D:=S^*S+D$.
Stationarity and its derivative in a selfadjoint direction $k$ give
\[
 \nabla\mathcal V(b_D)+D=0,\qquad
 D_Db_D[k]=-E_m(Q_D^{-1}kQ_D^{-1})=:-\mathcal A_D(k),
 \qquad \mathfrak H_D\mathcal A_D=\id.
\]
The map $\mathcal A_D$ is completely positive and selfadjoint for the trace pairing.
Moreover
\[
 \langle k,\mathcal A_D(k)\rangle
  =(\Tr_m\otimes\tau)
       ((Q_D^{-1/2}kQ_D^{-1/2})^2)>0
       \qquad(k=k^*\ne0).
\]
Faithfulness and invertibility of $Q_D$ give strictness.
Thus $\mathcal A_D$ is positive definite on the finite-dimensional real space, so $\mathfrak H_D=\mathcal A_D^{-1}>0$ and \eqref{eq:brown-inverse-hessian} follows.
\end{proof}

The same formula at $D=t1_m\downarrow0$ shows that, whenever $S$ is boundedly invertible, the Hessian at its unregularized minimizer is positive definite with inverse $k\mapsto E_m((S^*S)^{-1}k(S^*S)^{-1})$.
This is a statement at the minimizer.
It does not imply global convexity of $\mathcal V$.
At positive regularizer one obtains the quadratic-form bounds
\[
 \lambda_{\min}(D)^2\id\le\mathfrak H_D
       \le(\|S\|^2+\|D\|)^2\id.
\]
Indeed the operator $Q_D^{-1/2}kQ_D^{-1/2}$ in the proof has Hilbert--Schmidt norm between $\|Q_D\|^{-1}\|k\|_{\rm HS}$ and $\lambda_{\min}(D)^{-1}\|k\|_{\rm HS}$.
The lower bound can degenerate as $D$ tends to zero.

\begin{proposition}\label{prop:brown-optimizer-density}
For each $\varepsilon>0$, the regularized logarithmic potential satisfies
\begin{equation}\label{eq:brown-envelope-transform}
 \partial_z u_\varepsilon(z)
       =-\frac1{2m}\Tr_m Z_\varepsilon(z)^*.
\end{equation}
Evaluate all derivatives of $F_\varepsilon$ at $(z,b_\varepsilon(z))$, and set
\[
 \mathfrak H:=D_b^2F_\varepsilon>0,\qquad
 h_x:=\partial_x\nabla_bF_\varepsilon,
 \qquad h_y:=\partial_y\nabla_bF_\varepsilon.
\]
Set $\beta_\varepsilon:=(2\pi)^{-1}\nabla_z^2u_\varepsilon$.
The first two terms below give the curvature in the two real directions with $b$ held fixed; the subtracted terms correct for the movement of the optimizer:
\begin{equation}\label{eq:brown-hessian-density}
 \begin{split}
 \beta_\varepsilon(z)=\frac1{4\pi m}\bigl(&
  2\langle1_m,\mathcal T_b^{-1}(1_m)\rangle_{\R}
 +2\langle i1_m,\mathcal T_b^{-1}(i1_m)\rangle_{\R}\\
 &-\langle h_x,\mathfrak H^{-1}h_x\rangle
  -\langle h_y,\mathfrak H^{-1}h_y\rangle\bigr),
 \qquad b=b_\varepsilon(z).
 \end{split}
\end{equation}
It is positive, and $\beta_\varepsilon(z)\dd^2z$ converges weakly to $\mu_T$ as $\varepsilon\downarrow0$.
\end{proposition}
\begin{proof}
For fixed positive $\varepsilon$, the resolvent formulas \eqref{eq:brown-regularized-optimizer} are real analytic in $x,y$.
At the minimizer the derivative with respect to $b$ vanishes, so differentiation of the minimum value uses only the explicit parameter derivative.
Viewed as a function of the constant term $a\in M_m(\C)$ at fixed $b$, the quadratic correction $\operatorname{Re}\Tr_m(a^*\mathcal T_b^{-1}(a))$ has directional derivative $2\langle h,\mathcal T_b^{-1}(a)\rangle_{\R}$ in any direction $h\in M_m(\C)$.
Since $\partial_xa_z=-1_m$ and $\partial_ya_z=-i1_m$, it follows that
\[
 \partial_xu_\varepsilon=-\frac1m\operatorname{Re}\Tr_m Z_\varepsilon,
 \qquad
 \partial_yu_\varepsilon=-\frac1m\operatorname{Im}\Tr_m Z_\varepsilon.
\]
This is \eqref{eq:brown-envelope-transform}.

Lemma~\ref{lem:brown-matrix-regularizer}, with $D=\varepsilon^21_m$, proves $\mathfrak H>0$.
Differentiating stationarity gives $\partial_xb_\varepsilon=-\mathfrak H^{-1}h_x$ and $\partial_yb_\varepsilon=-\mathfrak H^{-1}h_y$.
Hence the real Hessian of the optimized value is the Schur complement
\begin{equation}\label{eq:brown-value-hessian}
 \partial_{jk}u_\varepsilon
  =\frac1{2m}\bigl(F_{jk}
        -\langle h_j,\mathfrak H^{-1}h_k\rangle\bigr),
 \qquad j,k\in\{x,y\}.
\end{equation}
At fixed $b$, $F_\varepsilon(z,b)$ is a real quadratic function of $x,y$, so $F_{xx}=2\langle1_m,\mathcal T_b^{-1}(1_m)\rangle_{\R}$ and $F_{yy}=2\langle i1_m,\mathcal T_b^{-1}(i1_m)\rangle_{\R}$.
Taking the normalized Laplacian proves \eqref{eq:brown-hessian-density}.

For the sign, put $Q:=S_z^*S_z+\varepsilon^21_m$ and $P:=S_zS_z^*+\varepsilon^21_m$.
Direct trace differentiation and $S_zQ^{-1}S_z^*=1_m-\varepsilon^2P^{-1}$ give
\[
 \partial_{\bar z}\partial_z u_\varepsilon
  =\tfrac12\varphi_m(Q^{-1}-Q^{-1}S_zQ^{-1}S_z^*)
  =\tfrac{\varepsilon^2}{2}\varphi_m(Q^{-1}P^{-1}).
\]
Thus
\begin{equation}\label{eq:positive-density}
 \beta_\varepsilon(z)=\frac{\varepsilon^2}{\pi}
                         \varphi_m(Q^{-1}P^{-1})>0.
\end{equation}
The trace equals that of the positive invertible operator $Q^{-1/2}P^{-1}Q^{-1/2}$; commutation is unnecessary.
The weak convergence follows from \cite[Chapter 11, Section 9, (11.14)--(11.15)]{MS17}, with the normalization in \eqref{eq:brown-definition}.
\end{proof}

Formula~\eqref{eq:brown-hessian-density} uses the positive minimizer, the inverse of $\mathcal T_b$, and two linear systems with the positive definite coefficient operator $\mathfrak H$ on selfadjoint matrices.
It provides another way to compute the same derivatives as the hermitized Dyson equation.
To make the comparison explicit, set
\[
 A_z:=\begin{pmatrix}0&a_z\\a_z^*&0\end{pmatrix},\qquad
 G^{-1}=i\varepsilon1_{2m}-A_z-\Theta(G),\qquad
 \operatorname{Im}G<0.
\]
With $E_{21}:=\left(\begin{smallmatrix}0&0\\1_m&0\end{smallmatrix}\right)$, differentiation gives the uniquely solvable equation
\begin{equation}\label{eq:linearized-dyson}
 X-G\Theta(X)G=-GE_{21}G,
\end{equation}
and
\begin{equation}\label{eq:potential-derivatives}
 \partial_z u_\varepsilon=\tfrac12\tr_mG_{21},\qquad
 \beta_\varepsilon=\frac1\pi\tr_mX_{21}.
\end{equation}
Indeed $G_{21}=-E_m(Q^{-1}S_z^*)=-Z_\varepsilon^*$ and $X=\partial_{\bar z}G$; invertibility of the linearized equation follows from the weighted contraction after \eqref{eq:imaginary-balance}.
Neither formulation gives a uniform zero-regularizer inverse bound.
A related Dyson-equation algorithm, which computes the regularized potential and Brown density of an admissible affine linearization through two linear systems, is developed in \cite[Theorem 1.5, Lemma 5.8 and Section 7]{CKMYZ26}.
Weak convergence permits atoms and curve-supported mass and does not justify pointwise convergence of the densities for arbitrary coefficients.

\begin{remark}[Linear stability of the Dyson equation]\label{rem:dyson-stability}
Writing $\mathcal C_G(X):=GXG$, the operator in \eqref{eq:linearized-dyson} is $\id-\mathcal C_G\Theta$.
Under the convention $M=-G$, it is the stability operator studied in \cite[Section 4.2, Proposition 4.4 and Theorem 2.6]{AEK19}.
Their quantitative estimates use a flatness assumption, and Theorem 2.6 also assumes spatial decay.
Our block covariance does not satisfy the strictly positive lower bound in the flatness assumption: for $P>0$, \eqref{eq:full-covariance} gives
\[
 \Theta\begin{pmatrix}P&0\\0&0\end{pmatrix}
       =\begin{pmatrix}0&0\\0&\eta^*(P)\end{pmatrix}.
\]
Here invertibility at positive $\varepsilon$ follows from the weighted estimate in Section~\ref{sec:dyson}.
At a critical point of $\mathcal V$, the direct geometric power-decay bounds for $\Psi$ and $\Psi^*$ in Section~\ref{sec:main-proof} instead produce an explicit bounded inverse of $S$ on the full Fock space without inverting the real-parameter Dyson linearization.
\end{remark}

\begin{remark}[Free circular addition and uniform density bounds]
\label{rem:brown-circular-addition}
Suppose $x$ is an operator in a finite tracial von Neumann algebra and $c_t$ is a circular element of variance $t>0$, scalar $*$-free from $x$.
Zhong's density formula for $x+c_t$ on its region where the subordination parameter is positive combines a two-resolvent term with the derivative of an implicitly determined parameter \cite[arXiv version, Theorem~4.2]{Zho26}.
This gives a useful comparison with the optimizer differentiation above.
Belinschi, Zhi Yin and Zhong prove, in this setting, that the regularized densities are uniformly bounded by $1/(\pi t)$ and that the limiting Brown measure is absolutely continuous with the same bound \cite[arXiv version, Theorem~7.10 and Lemma~7.11]{BYZ24}.
Such a bound supplies the control needed when the regularizer tends to zero.
The scalar freeness and nonzero circular variance in these results are additional assumptions; the general matrix-coefficient formula \eqref{eq:brown-hessian-density} does not supply them.
\end{remark}

The deterministic example at the end of this section checks the normalization and both real-direction contributions in \eqref{eq:brown-hessian-density}.

\subsection{Recoveries and examples}
If $a_0,a_j$ are selfadjoint, $T=T^*$ and the smaller matrix Cauchy transform satisfies
\[
 g(w):=E_m((w1_m-T)^{-1}),\qquad
 g(w)^{-1}=w1_m-a_0-\eta(g(w)),\qquad
 \operatorname{Im}g(w)<0\quad(\operatorname{Im}w>0).
\]
Its normalized trace recovers interval masses and atoms by \eqref{eq:stieltjes-interval} and \eqref{eq:stieltjes-atom}; the potential is given by \eqref{eq:selfadjoint-potential}.
For a selfadjoint operator the Brown measure equals its scalar spectral measure on the real line \cite[Chapter 11, p.~270]{MS17}, and faithfulness identifies its support with the spectrum.
The gap criterion in Section~\ref{subsec:gap-tools} therefore applies directly.

When $a_0,\ldots,a_n$ are selfadjoint and $\eta(b)=\sigma\tr_m(b)1_m$ with $\sigma>0$, Proposition~\ref{prop:minmax-isotropic} reduces the calculation to the two real variables $p,q$.
The density of the spectral measure of $T$ is $q(X^{-1}(x))/(\pi\sigma)$, as stated in \eqref{eq:minmax-isotropic-density}.
This is a spectral density on the real line, rather than a planar Brown density; the planar densities in Proposition~\ref{prop:brown-radial-details} apply under their respective hypotheses.

For a scalar circular variable of variance $v>0$, put $\eta(b)=vb$ and $\rho=0$.
In \eqref{eq:brown-radial-envelope}, the substitution $t=v+b^{-1}>v$ gives
\[
 f(s)=\frac12\inf_{t>v}\{\log t-1+s/t\}
 =\begin{cases}
   \tfrac12(\log v-1+s/v),&0\le s\le v,\\
   \tfrac12\log s,&s\ge v.
  \end{cases}
\]
For $s\le v$ the infimum is the limit at $t=v$; for $s>v$ it is attained at $t=s$.
Thus $F(s)=\min\{s/v,1\}$ and $\beta(z)=(\pi v)^{-1}\mathbf{1}_{\{|z|^2<v\}}$, the normalized uniform law on the disk of radius $\sqrt v$.
If instead $T=\operatorname{diag}(c,0)$ with $c$ standard circular, the normalized potential is the mean of the two diagonal potentials.
It gives half the circular law and half an atom at zero, illustrating the possibility allowed by \eqref{eq:brown-radial-density}.
More generally, invariant block decompositions give weighted sums of the Brown measures of the diagonal blocks; in a $\mathrm{II}_1$-factor this is \cite[Proposition~6.5]{HS09}, with the weights given by the traces of the block projections.

Finally, for the scalar deterministic pencil $T=\lambda$,
\[
 F_\varepsilon(z,b)=-\log b-1+(|\lambda-z|^2+\varepsilon^2)b,
 \qquad b_\varepsilon=(|\lambda-z|^2+\varepsilon^2)^{-1}.
\]
Its Hessian is $b_\varepsilon^{-2}$ and its mixed derivatives are $h_x=2(x-\operatorname{Re}\lambda)$, $h_y=2(y-\operatorname{Im}\lambda)$.
Substitution into \eqref{eq:brown-hessian-density} yields
\[
 \beta_\varepsilon(z)=
 \frac{\varepsilon^2}{\pi(|\lambda-z|^2+\varepsilon^2)^2}.
\]
Polar integration gives total mass one, and the mass outside every fixed neighborhood of $\lambda$ tends to zero.
Hence the limiting measure is $\delta_\lambda$, in agreement with the determinant potential.
This also verifies the signs and both real-direction contributions in the Hessian formula.

%% file: sections/comparison-appendix.tex
\section{Proof of the global Hilbert--Schmidt comparison}
\label{app:comparison}

We prove Lemma~\ref{lem:hs-global}, retaining a positive regularizer until the last step.
All traces on matrix algebras and their corners are unnormalized.
Set $K:=\id+\Psi$ and
\[
 \ell_\varepsilon(a):=\tfrac12\varphi_m
       \log((a+T_\Psi)^2+\varepsilon^21_m),\qquad
 F_\varepsilon(a):=\ell_\varepsilon(a)
       -\tfrac1{2m}\Tr_m(aK^{-1}(a)),\quad a=a^*.
\]
We will establish the uniform bound
\begin{equation}\label{eq:hs-regularized-global}
 F_\varepsilon(a)\le-\tfrac12+
              \frac{\varepsilon+\varepsilon^2/2}{1-\theta},
 \qquad \theta=\|\Psi\|_{2\to2}<1.
\end{equation}

We maximize the regularized difference $F_\varepsilon$ over the selfadjoint constant term $a$.
At a maximizer, the Dyson equation forces the absolute determinant on the support of the real part of the expected resolvent to equal one.
Using the inverse comparison below to eliminate this corner leaves a positive matrix equation on the kernel, to which Lemma~\ref{lem:imaginary-minimum} applies.

\subsection{An inverse comparison}
If $A=A^*$ has $\|A\|\le\theta<1$ on a finite-dimensional Hilbert space $\mathcal H$ and $J=J^*=J^{-1}$, then
\begin{equation}\label{eq:hs-involution-inverse}
 L:=(J-A)^{-1}\le(\id-A)^{-1},\qquad
 \|L\|\le(1-\theta)^{-1}.
\end{equation}
The norm bound follows by factoring $J-A=J(\id-JA)$ and using the Neumann series.
To prove the order bound, put $D_0:=\id-A>0$, $P:=(\id-J)/2$, and $T:=D_0^{-1/2}PD_0^{-1/2}$.
Then $P$ is an orthogonal projection with $J=\id-2P$, so $J-A=D_0^{1/2}(\id-2T)D_0^{1/2}$.
Moreover, $D_0^{-1}\ge(1+\theta)^{-1}\id>\tfrac12\id$, so $PD_0^{-1}P$ vanishes on $\ker P$ and exceeds $\tfrac12\id$ on $\operatorname{ran}P$.
Since $T=(PD_0^{-1/2})^*(PD_0^{-1/2})$ and $PD_0^{-1}P$ have the same nonzero eigenvalues, $\spec(T)\subseteq\{0\}\cup(\tfrac12,\infty)$.
On this set $(1-2t)^{-1}\le1$, so spectral calculus gives $(\id-2T)^{-1}\le\id$, and conjugating by $D_0^{-1/2}$ yields $(J-A)^{-1}=D_0^{-1/2}(\id-2T)^{-1}D_0^{-1/2}\le D_0^{-1}$, proving \eqref{eq:hs-involution-inverse}.

There is an additional positivity-preservation fact when $A$ is a completely positive map and $J(x)=uxu$ with $u=u^*=u^{-1}$:
\begin{equation}\label{eq:hs-inverse-cp}
 L=\sum_{k\ge0}(JA)^kJ
\end{equation}
is completely positive.
Each summand is completely positive and the series converges in norm.
This does not assert that $L$ is positive as a Hilbert--Schmidt operator; the order comparison in \eqref{eq:hs-involution-inverse} is a separate assertion.

\subsection{A maximum over the constant term}
For fixed $\varepsilon>0$, the function $F_\varepsilon$ attains its global maximum on the real vector space of selfadjoint matrices.
Indeed, $K^{-1}\ge(1+\theta)^{-1}\id$, whereas
\[
 \ell_\varepsilon(a)\le\tfrac12
       \log((\|a\|+\|T_\Psi\|)^2+\varepsilon^2).
\]
The negative quadratic term consequently dominates as $\|a\|_{\rm HS}\rightarrow\infty$.
Continuity gives a maximum.

Fix a maximizing $a$, and write
\[
 R:=E_m((a+T_\Psi-i\varepsilon1_m)^{-1})=H+iQ,
 \qquad H=H^*,\quad Q>0.
\]
Differentiation under the trace gives $d\ell_\varepsilon(a)[h]=m^{-1}\Tr_m(Hh)$ for $h=h^*$.
For example, differentiate $(a+T_\Psi)^2+\varepsilon^21_m$ and use the traced logarithmic derivative and cyclicity.
Stationarity therefore gives $H=K^{-1}(a)$.
The Dyson equation becomes
\begin{equation}\label{eq:hs-maximal-dyson}
 R^{-1}=a-\Psi(R)-i\varepsilon1_m=H-iB,
 \qquad B:=\Psi(Q)+\varepsilon1_m>0.
\end{equation}
The logarithmic primitive \eqref{eq:selfadjoint-potential} gives
\[
 \ell_\varepsilon(a)=-\frac1m\log|\det R|
       +\frac1{2m}\Tr_m(H\Psi(H)-Q\Psi(Q)).
\]
Taking real traces in $RR^{-1}=1_m$ yields $\Tr_m H^2+\Tr_m(Q\Psi(Q))+\varepsilon\Tr_m Q=m$.
Thus
\begin{equation}\label{eq:hs-maximal-value}
 F_\varepsilon(a)=-\tfrac12-\frac1m\log|\det R|
                         +\frac{\varepsilon}{2m}\Tr_m Q.
\end{equation}
We next control the last two terms, including when $H$ has a kernel.

\subsection{The support and kernel of the real part}
Multiplying \eqref{eq:hs-maximal-dyson} in both orders gives $[Q,B]+i[Q+B,H]=0$.
The first summand is skewadjoint and the second is selfadjoint, so each vanishes.
The matrix $QH-HB$ is then selfadjoint.
Separating the two parts of $H^2+QB+i(QH-HB)=1_m$ gives
\begin{equation}\label{eq:hs-support-identities}
 QB=BQ=1_m-H^2,\qquad QH=HB,\qquad HQ=BH.
\end{equation}
Let $e$ be the orthogonal projection onto the range of $H$, let $f:=1_m-e$, and put $d:=\operatorname{rank}e$, $r:=\operatorname{rank}f$.
The matrices $Q,B,R$ commute with these projections, since $Q$ and $B$ commute with $H^2$.

On the $e$-corner the matrix $H_e$ is invertible.
Set $u:=\operatorname{sgn}(H_e)$, the selfadjoint unitary with eigenvalues the signs of the eigenvalues of $H_e$.
Since $Q_e$ commutes with $|H_e|$, \eqref{eq:hs-support-identities} implies $B_e=uQ_eu$.
Consequently $R_e^{-1}=uR_e^*u$, so $|\det R_e|=1$.
On the $f$-corner, $H_f=0$, and the same identities give $R_f=iQ_f$, $B_f=Q_f^{-1}$.
Therefore
\begin{equation}\label{eq:hs-kernel-determinant}
 \log|\det R|=\log\det Q_f.
\end{equation}
When a corner is absent, its determinant is one and its trace is zero.

For $v,w\in\{e,f\}$ write $\Psi_{vw}(x):=v\Psi(wxw)v$ for the maps between the corner matrix algebras $M_e:=eM_m(\C)e$ and $M_f:=fM_m(\C)f$.
On their direct sum the compressed map is selfadjoint, has norm at most $\theta$, and has mutually adjoint off-diagonal blocks.
Each block preserves complete positivity.

Assume first that $e\ne0$, and let $A:=\Psi_{ee}$, $J(x):=uxu$, $L:=(J-A)^{-1}$.
By \eqref{eq:hs-involution-inverse}--\eqref{eq:hs-inverse-cp}, $L$ is selfadjoint and completely positive, with $\|L\|\le(1-\theta)^{-1}$ and $L\le(\id-A)^{-1}$.
The $e$-part of $B=\Psi(Q)+\varepsilon1_m$ gives
\begin{equation}\label{eq:hs-support-elimination}
 Q_e=L\Psi_{ef}(Q_f)+\varepsilon L(e).
\end{equation}
On the $f$-corner define
\begin{equation}\label{eq:hs-effective-data}
 \Phi:=\Psi_{ff}+\Psi_{fe}L\Psi_{ef},\qquad
 D:=f+\Psi_{fe}(L(e)).
\end{equation}
Then $\Phi$ is completely positive and Hilbert--Schmidt selfadjoint, and $D\ge f>0$ on this corner.
Moreover $\id_f-\Phi>0$ as a Hilbert--Schmidt operator.
Indeed, the positive block operator $\id-\Psi|_{M_e\oplus M_f}$ has positive Schur complement
\[
 \id_f-\Psi_{ff}-\Psi_{fe}(\id_e-A)^{-1}\Psi_{ef}>0.
\]
Replacing $(\id_e-A)^{-1}$ by the smaller operator $L$ preserves this inequality.
In particular,
\begin{equation}\label{eq:hs-effective-trace}
 \Tr_m\Phi(f)<r\quad\text{if }r>0.
\end{equation}
The remaining Dyson equation and the trace of \eqref{eq:hs-support-elimination} now read
\begin{equation}\label{eq:hs-effective-equation}
 Q_f^{-1}=\Phi(Q_f)+\varepsilon D,\qquad
 \Tr_m Q=\Tr_m(DQ_f)+\varepsilon\Tr_m L(e).
\end{equation}
The second equality uses selfadjointness of $L$ and $\Psi_{ef}^*=\Psi_{fe}$.
If $e=0$, take $\Phi:=\Psi$, $D:=1_m$ and omit all terms containing $L$; the same conclusions hold.

\subsection{The positive-cone estimate}
Substituting \eqref{eq:hs-kernel-determinant} and the trace identity in \eqref{eq:hs-effective-equation} into \eqref{eq:hs-maximal-value} leaves
\[
 F_\varepsilon(a)=-\tfrac12+
   \frac1m\left(-\log\det Q_f+\frac{\varepsilon}{2}\Tr_m(DQ_f)\right)
   +\frac{\varepsilon^2}{2m}\Tr_m L(e).
\]
Suppose $r>0$.
Lemma~\ref{lem:imaginary-minimum}, applied on the $f$-corner with covariance $\Phi$ and positive matrix parameter $\varepsilon D$, shows that $Q_f$ minimizes
\[
 -\log\det x+\varepsilon\Tr_m(Dx)+\tfrac12\Tr_m(x\Phi(x)),
 \qquad x>0\text{ on }f\C^m.
\]
Comparison with $x=f$, together with the trace of \eqref{eq:hs-effective-equation} multiplied by $Q_f$, yields
\[
 \log\det Q_f\ge\frac\varepsilon2\Tr_m(DQ_f)
       -\varepsilon\Tr_m D+\tfrac12(r-\Tr_m\Phi(f)).
\]
Substituting this lower bound for $\log\det Q_f$ into the preceding display for $F_\varepsilon(a)$ cancels the terms containing $\Tr_m(DQ_f)$, and the last term is nonnegative by \eqref{eq:hs-effective-trace}.
We obtain
\begin{equation}\label{eq:hs-uniform-errors}
 F_\varepsilon(a)\le-\tfrac12+\frac\varepsilon m\Tr_m D
                          +\frac{\varepsilon^2}{2m}\Tr_m L(e).
\end{equation}
If $f=0$, \eqref{eq:hs-kernel-determinant} and \eqref{eq:hs-support-elimination} give the same bound with the $D$-term omitted.

These error terms are uniform over the maximizing matrices $a$ and the support projections of the associated matrices $H$.
Since the Hilbert--Schmidt norm of a rank-$d$ identity is $\sqrt d$, complete positivity and the norm bounds give
\[
 0\le\Tr_m L(e)\le\frac d{1-\theta},\qquad
 \Tr_m D\le r+\frac{\theta\sqrt{dr}}{1-\theta}
                  \le\frac m{1-\theta}.
\]
Thus \eqref{eq:hs-uniform-errors} implies \eqref{eq:hs-regularized-global} at every maximum and hence at every selfadjoint constant term $a$.
Finally, spectral integration gives $\ell_\varepsilon(a)\downarrow\log\Delta(a+T_\Psi)$ as $\varepsilon\downarrow0$.
This proves \eqref{eq:hs-global-comparison}, including a limit of $-\infty$.